\documentclass[11pt]{article}

\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,backgrounds}
\usepackage{xurl}
\usepackage{aliascnt}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\definecolor{navy}{HTML}{1E3A5F}
\definecolor{slate}{HTML}{334155}
\definecolor{steel}{HTML}{2B5B84}
\definecolor{tealc}{HTML}{1F7A6E}
\definecolor{amberc}{HTML}{B45309}
\definecolor{lightbg}{HTML}{F1F5F9}
\definecolor{steelbg}{HTML}{E8F1F8}
\definecolor{tealbg}{HTML}{E6F4F1}
\definecolor{amberbg}{HTML}{FEF3C7}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{Lemma}{Lemmas}

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{Proposition}{Propositions}

\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\crefname{corollary}{Corollary}{Corollaries}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\crefname{definition}{Definition}{Definitions}

\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{Remark}{Remarks}

\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\blambda}{\boldsymbol{\lambda}}
\newcommand{\ba}{\mathbf{a}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\real}{\mathrm{real}}
\newcommand{\pack}{\mathrm{pack}}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\pkt}{\mathrm{pkt}}
\newcommand{\polylog}{\operatorname{polylog}}

\numberwithin{equation}{section}

\title{\vspace{-1.3cm}Circuits of size $t$ have depth slightly below $t^{3/4}$}

\author{Communicated by Florian Speelman\thanks{QuSoft, University of Amsterdam. See the \emph{Disclosure of AI Use} section before the references for authorship and provenance details.}}

\date{December 2026\vspace{-0.3cm}}
\hypersetup{
  pdftitle={Circuits of size t have depth slightly below t\string^(3/4)},
  pdfauthor={Communicated by Florian Speelman}
}

\begin{document}

\maketitle

\begin{abstract}
A recent note by Claude (Anthropic \texttt{crypto-notes}, Note~160) showed that every Boolean circuit of $t$ fan-in-two gates has an equivalent Boolean formula of depth $O(t^{3/4}\log^2 t)$. We give a modified construction of depth $O(t^{3/4}/\sqrt{\log\log t})$, bringing the bound below $t^{3/4}$. The construction is nonuniform, allows formulas of exponential size, and holds over either the XOR--AND or the De Morgan basis (with constants and negation).
\end{abstract}

\emph{Author's note: While trying to find out whether Anthropic's Note 160 could be useful for depth reduction in quantum circuits, following up on~\cite{FS26,FS26b}, I encountered this result, without requiring any insight (my contribution was mostly contained to asking Astra~6.3 whether the result could be further improved). 
This resulting document is mostly an AI artifact; the correctness of the result has been checked by various other LLMs, and the write-up is entirely AI generated.}

\section{Introduction}
\label{sec:intro}

How shallow can a Boolean formula (or equivalently, a fan-in-two Boolean circuit) be when computing the same function as an arbitrary fan-in-two Boolean circuit of size $t$? Fifty years ago, Paterson and Valiant~\cite{PV76} proved that every circuit of size $t$ can be simulated by a formula of depth $O(t/\log t)$, paralleling the $O(t/\log t)$ space simulation of time-$t$ multitape Turing machines by Hopcroft, Paul, and Valiant~\cite{HPV77} and the uniform parallel-time analogue of Dymond and Tompa~\cite{DT85}. For decades, $O(t/\log t)$ stood as the best worst-case depth upper bound for general bounded-fan-in circuits.

Williams~\cite{Wil25} used the $O(\log n \cdot \log\log n)$-space Tree Evaluation algorithm of Cook and Mertz~\cite{CM24}, building on catalytic storage reuse~\cite{BCKLS14}, to simulate time-$t$ multitape machines in space $O(\sqrt{t\log t})$. His result also gives a $\sqrt{t}\polylog(t)$-space simulation of size-$t$ circuits, improved to $O(\sqrt{t\log t})$ by Shalunov~\cite{Sha26}. The classical simulation $\mathsf{SPACE}(S) \subseteq \mathsf{DEPTH}(O(S^2))$ for $S$ at least logarithmic~\cite{Sav70,Bor77} would give only $O(t\log t)$ depth from this space bound.

Claude~\cite[Theorem~1.1]{Cla26} bypassed the quadratic overhead by applying finite-field interpolation directly to Boolean circuits. The resulting formula has depth $O(t^{3/4}\log^2 t)$. Note~160 also gives a uniform simulation in alternating time~\cite[Theorem~1.2]{Cla26}.

Here we improve the circuit-to-formula bound to $o(t^{3/4})$.

\begin{theorem}[Main Theorem]
\label{thm:main}
Every Boolean circuit $\cC$ of $t \ge 4$ gates of fan-in at most two, with one designated output, has an equivalent Boolean formula of depth
\begin{equation}
\label{eq:main-bound}
  O\!\left(\frac{t^{3/4}}{\sqrt{\log\log t}}\right).
\end{equation}
The same asymptotic depth bound holds both over the XOR--AND basis (allowing constants and negation) and over the De Morgan basis $\{\wedge,\vee,\neg\}$ (allowing constants).
\end{theorem}

We prove a nonuniform bound. Unfolding a depth-$D$ circuit gives a formula with at most $2^D$ leaves, and conversely Spira's theorem~\cite{Spi71} balances any formula of leaf size $S$ to depth $O(1+\log S)$; thus \Cref{thm:main} yields formulas of leaf size $2^{O(t^{3/4}/\sqrt{\log\log t})}$. \Cref{tab:comparison} compares the depth and space bounds.

\paragraph{Related work.}
The classical $O(t/\log t)$ bounds~\cite{PV76,HPV77,DT85} are related to graph pebbling, for which Paul, Tarjan, and Celoni~\cite{PTC77} proved a matching $\Omega(t/\log t)$ lower bound. As observed in Note~160~\cite[Section~4]{Cla26}, a polynomial saving in depth for general circuits cannot always map monotone circuits to monotone circuits. For the generation problem on the $N$-vertex graphs of~\cite{PTC77}, with $\polylog(N)$ possible values per vertex, monotone circuits of size $N\polylog(N)$ suffice, while the communication lower bound of de~Rezende et al.~\cite[Lemma~4.7 of the full version]{dRMN+20} implies monotone depth $\Omega(N/\log N)$. Our construction uses cancellation in characteristic two.

For restricted circuit classes, G{\'a}l and Jang obtained depth $O(\sqrt{t\log t})$ for layered circuits~\cite{GJ11} and $O(\sqrt{t})$ when every $s$-gate subcircuit has a balanced separator of size $O(\sqrt{s})$, as in planar circuits~\cite{GJ16}. Paul, Prau{\ss}, and Reischuk~\cite{PPR80} simulated time-$t$ one-tape machines on inputs of length $n$ in alternating time $O(n+\sqrt{t})$ (see~\cite{CKS81} for alternation). Valiant~\cite{Val77} studied graph-theoretic depth reduction by edge removal.

The Cook--Mertz procedure~\cite{CM24} builds on register programs~\cite{BC92} and catalytic computation~\cite{BCKLS14}. Running a program on all initial register contents also appears in amortized branching programs~\cite{Pot17,CM22}. See Mertz~\cite{Mer23} for a survey. Goldreich~\cite{Gol25} explains the procedure as polynomial interpolation on a line, as in random self-reductions~\cite{BF90,Lip91}. Henzinger, Pyne, and Ragavan~\cite{HPR26} relate it to private information retrieval. Sibgatullin and Williams~\cite{SW26} extend the simulation of~\cite{Wil25} beyond multitape machines.

\begin{table}[t]
\centering
\caption{Worst-case depth and space upper bounds for evaluating a general size-$t$ fan-in-two Boolean circuit (all logarithms are binary).}
\label{tab:comparison}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Measure & Upper Bound & Primary Technique \\
\midrule
Paterson--Valiant~\cite{PV76} & Depth & $O(t / \log t)$ & Pebbling / separator recursion \\
Shalunov~\cite{Sha26} (after~\cite{Wil25}) & Space & $O(\sqrt{t\log t})$ & Cook--Mertz~\cite{CM24} Tree Evaluation \\
\quad + Savitch~\cite{Sav70}, Borodin~\cite{Bor77} & Depth & $O(t\log t)$ & $\mathsf{SPACE}(S) \subseteq \mathsf{DEPTH}(O(S^2))$ \\
Claude~\cite{Cla26} (Note~160, Thm.~1.1) & Depth & $O(t^{3/4}\log^2 t)$ & Finite-field guess recycling \\
\textbf{This paper (\Cref{thm:main})} & \textbf{Depth} & $\boldsymbol{O(t^{3/4}/\sqrt{\log\log t})}$ & \textbf{Recycling with variable delays} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Technical Overview}
\label{sec:overview}

Following Note~160, we sum over all initial register contents and one nonzero field scalar per batch. Within a phase, every batch reads its guesses before any register is updated. This allows batches that depend on each other to run in parallel. Interpolation ensures that the full sum recovers the true output.

\begin{enumerate}[leftmargin=*,itemsep=3pt]
  \item \textbf{One field for nested sums (\Cref{sec:recycling}).}
  Note~160 keeps coefficients from different blocks separate in a tensor product to implement projections onto bits~\cite[Sections~2.5 and~7.1]{Cla26}. We dispense with those projections by working in a single ambient field $K=\F_{2^{2^L}}$, where $L=\lceil\log t\rceil$, which contains every subfield $F$ of power-of-two binary dimension $2u\le 2^L$. Because the linear maps in \Cref{lem:recycling} extend to $K$, the polynomial from an inner call can be evaluated directly on $K$-valued guesses in an outer call, extracting a bit only at the end. For convenience, the cancellation identity $\sum_{\lambda\in F^\times}g(\lambda)=g(0)$ for $\deg g < |F|-1$ holds in characteristic two for all $g\in K[\zeta]$ regardless of whether the coefficients lie in $F$, so \Cref{lem:recycling} composes uniformly over $K$ without tracking subfield containment (though in our two-level application each inner subfield happens to sit inside the outer one).

  \item \textbf{Matching reuse delays to degree (\Cref{sec:recycling}).}
  Let $P$ and $H$ be the storage and phase budgets. For a parameter $\gamma\ge 1$, we allow reads of degree at most $2^{\gamma(j-1)}$ in phase $j$. An output polynomial of degree at most $2^{\gamma d}$ can then update a slot with degree at most $2^{\gamma(j-1+d)}$, within the read bound for phase $j+d$. Only the slot must wait. Later batches can use the original guess immediately. Under the size and padding conditions of \Cref{lem:recycling}, a total delay of $O(PH)$ suffices for $O(H)$ phases with $O(P)$ register bits.

  \item \textbf{Two averages over wire lengths (\Cref{sec:interval,sec:schedule}).}
  Write $\ell=\log L$. In our application, the depth cost is $O(t/H+H\Delta)$, where the first term pays for summing over registers and scalars, and $\Delta$ bounds the depth of a batch. We aim for $\Delta=O(H^2/\ell^2)$. Balancing $t/H$ with $H^3/\ell^2$ then gives $H=(t\ell^2)^{1/4}$.
  \begin{itemize}[leftmargin=1.5em,itemsep=2pt]
    \item \emph{Inner average.} For an $n$-gate piece and a scale $G=2^\alpha$ in the range of \Cref{lem:interval}, we group intervals of length $k=2^\beta$ into chunks of $G^2$ intervals. We choose $\beta$ and the offset so that only $O(n\alpha/(\ell\beta))$ gates feed other intervals in the same chunk. Pass~1 returns these marked gates using truth-table polynomials with delay $\beta+1$. Pass~2 evaluates \emph{all} gates, including the marked ones, in lockstep with delay~$1$. Recycling gives degree $2^{O(G)}$ and depth $O(n\alpha/(G\ell))$.
    \item \emph{Outer average.} At an outer scale $G=2^\alpha$, set $B\asymp H^2G$ and $s\asymp\alpha\ell$, both powers of two. We process stage $i$ of interval $q$ at time $q+i$, using pieces of length $B/2^i$ and delay $d_i=s/2^i$. All stages at the same time share one scalar. Thus $O(t/B)$ scalars of $O(GH)$ bits each cost $O(t/H)$ in depth. Applying the inner bound at scale $Gd_i$ cancels the factor $2^{-i}$ in the piece length. Since $\log d_i=o(\alpha)$, every stage costs $O(B\alpha/(Gs\ell))=O(H^2/\ell^2)$ depth. Averaging over $L^{1/4}\le\alpha\le\sqrt L$ and the outer offset keeps the total delay $O(t)$ for some choice, so $P=\lceil t/H\rceil$ suffices up to constant factors.
  \end{itemize}
\end{enumerate}

\paragraph{Organization.}
\Cref{sec:prelim} sets out the model and notation. \Cref{sec:recycling} proves the recycling lemma. \Cref{sec:interval} applies it to one gate interval, and \Cref{sec:schedule} applies it again to the full circuit. \Cref{sec:concluding} discusses further questions.

\section{Preliminaries and Notation}
\label{sec:prelim}

We write $\log$ for the base-$2$ logarithm and $\ln$ for the natural logarithm. For a Boolean circuit of $t \ge 4$ gates, set
\[
  L := \lceil \log t \rceil \ge 2, \qquad \ell := \log L \ge 1.
\]
For any statement $E$, we use the Iverson bracket $[E] \in \{0,1\}$ (equal to $1$ if $E$ holds and $0$ otherwise).

\paragraph{Circuits, formulas, and bases.}
A Boolean circuit $\cC$ of size $t$ consists of $t$ gates numbered $1,\dots,t$ in topological order, each of fan-in at most~$2$ (so gates of fan-in~$0$ computing constants $0,1$, gates of fan-in~$1$ computing identity or negation, and gates with two wires coming from the same source are all permitted). Each incoming wire of gate $w$ originates either from a primary input coordinate $\xi_j$ of an input vector $\xi = (\xi_1,\dots,\xi_N) \in \{0,1\}^N$ or from an earlier gate $w' < w$. Since the $t$ gates reference at most $2t$ primary input wires altogether, the ambient input dimension $N$ is arbitrary and plays no role in our complexity parameters. The circuit specifies one designated output; if this output is a primary input or a constant rather than a gate, a formula of depth $0$ already computes it, so we assume without loss of generality that the designated output is one of the $t$ gates.

We measure depth primarily over the \emph{XOR--AND basis}, consisting of binary XOR ($\oplus$) and binary AND ($\wedge$) gates together with constants $\{0,1\}$ and unary negation ($\neg$). Every fan-in-at-most-two Boolean gate of $\cC$ computes a polynomial $c_0 + c_1 a + c_2 b + c_3 ab$ over $\F_2$ of formal degree at most~$2$ in its input wires (in particular, $a \vee b = a \oplus b \oplus (a \wedge b)$ and $\neg a = 1 \oplus a$). We count formula size by leaves, including constant leaves. Unfolding a depth-$D$ circuit preserves depth and gives at most $2^D$ leaves. To convert a depth-$D$ circuit over the XOR--AND basis into the De Morgan basis $\{\wedge,\vee,\neg\}$ (with constants), we compute the pair $(w, \neg w)$ for every wire $w$ in parallel: primary inputs and constants take depth at most~$1$; negation swaps the pair in depth~$0$; $(w_1 \wedge w_2, \neg(w_1 \wedge w_2)) = (w_1 \wedge w_2, (\neg w_1) \vee (\neg w_2))$ takes depth~$1$; and $(w_1 \oplus w_2, \neg(w_1 \oplus w_2)) = ((w_1 \wedge \neg w_2) \vee (\neg w_1 \wedge w_2),\; (w_1 \wedge w_2) \vee (\neg w_1 \wedge \neg w_2))$ takes depth~$2$. Thus De Morgan depth increases by at most a factor of $2$ (plus~$1$), establishing the equivalence of both bases in \Cref{thm:main}.

Finally, for any fixed threshold $t_1 \ge 4$, circuits with $4 \le t < t_1$ trivially unfold to formulas of depth at most $3t \le 3t_1 = O(t^{3/4}/\sqrt{\log\log t})$ (converting each gate into the target basis in constant depth, with $\log\log 4 = 1$). Hence it suffices to prove \Cref{thm:main} for all $t$ above a sufficiently large absolute constant $t_1$.

\paragraph{Ambient field and nested subfields.}
Let $K := \F_{2^{2^L}}$ denote the finite field of order $2^{2^L}$, which is a vector space of dimension $2^L$ over $\F_2$. Fix once and for all an $\F_2$-basis $(\eta_1, \dots, \eta_{2^L})$ of $K$ with $\eta_1 = 1$. Every element $a \in K$ is represented in binary circuits by its coordinate vector $(a_1,\dots,a_{2^L}) \in \{0,1\}^{2^L}$ in this basis, so that $a = \sum_{\nu=1}^{2^L} a_\nu \eta_\nu$. In particular, a bit $a \in \{0,1\} \subseteq K$ has binary representation $(a, 0, \dots, 0)$, and extracting the $\eta_1$-coordinate of an element known to lie in $\{0,1\} \subseteq K$ recovers that bit at depth~$0$.

Whenever $u$ is a power of two satisfying $2u \le 2^L$, the integer $2u$ divides $2^L$, so $K$ contains a unique subfield $F \subseteq K$ of binary dimension $2u$ (i.e., $|F| = 2^{2u}$). Explicitly, in an algebraic closure $\overline{\F}_2$, the subfield of size $2^\mu$ is the root set of $\zeta^{2^\mu} - \zeta$, and $\zeta^{2^{\mu_1}} - \zeta$ divides $\zeta^{2^{\mu_2}} - \zeta$ whenever $\mu_1 \mid \mu_2$.

\paragraph{Polynomial extensions over $K$.}
A polynomial $f \in K[V_1,\dots,V_m]$ is a \emph{polynomial extension} of a Boolean function $\phi \colon \{0,1\}^m \to \{0,1\}$ if $f(a_1,\dots,a_m) = \phi(a_1,\dots,a_m)$ as an equality in $K$ for every $(a_1,\dots,a_m) \in \{0,1\}^m$ (identifying $\{0,1\}$ with $\F_2 \subseteq K$). Throughout, \emph{degree} means formal total degree as an element of a polynomial ring over $K$. When we say that a polynomial (or vector of polynomials) over $K$ is \emph{evaluable on arbitrary $K$-inputs in binary depth $\Delta$}, we mean that there exists a fan-in-two Boolean circuit over the XOR--AND basis of depth at most $\Delta$ taking the $2^L$-bit representations of arbitrary $K$-inputs and outputting the $2^L$-bit representations of the polynomial values in $K$.

\begin{proposition}[Binary depth of arithmetic in $K$]
\label{prop:field-depth}
With elements of $K = \F_{2^{2^L}}$ represented in the fixed $\F_2$-basis $(\eta_1,\dots,\eta_{2^L})$ with $\eta_1 = 1$, the following binary depth bounds hold over the XOR--AND basis:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
  \item \emph{Balanced sum:} The sum of $m \ge 1$ elements of $K$ can be computed in binary depth $\lceil \log m \rceil$ (in particular, at most $2^S$ summands take depth at most $S$ for integer $S \ge 0$). Adding the constant $1 = \eta_1$ to an element of $K$ takes depth $1$.
  \item \emph{Fixed $\F_2$-linear maps:} Any fixed $\F_2$-linear map $T \colon K^{m_1} \to K^{m_2}$ ($m_1 \ge 1$) can be computed in binary depth at most $L + \lceil \log m_1 \rceil$. In particular, any $K$-linear map $K^{2u} \to K^u$ with $2u \le 2^L$ has depth at most $2L$, and any $\F_2$-matrix in $\F_2^{2u \times 2u}$ acting coordinatewise on $K^{2u}$ has depth at most $\lceil \log(2u) \rceil \le L$.
  \item \emph{Field multiplication:} The product of two elements of $K$ can be computed in binary depth at most $2L + 1$.
  \item \emph{Balanced product:} The product of $m \ge 1$ elements of $K$ can be computed in binary depth at most $(2L + 1)\lceil \log m \rceil$ (and an empty product $m = 0$ equals $1$ at depth $0$).
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(a)}~Addition in $K$ is coordinatewise XOR over $\F_2$. Combining $m$ elements in a balanced binary tree of XOR gates takes depth $\lceil \log m \rceil$ on each coordinate in parallel. Adding $1 = \eta_1$ simply negates the first coordinate wire (depth~$1$).

\textup{(b)}~An input in $K^{m_1}$ consists of $m_1 2^L$ binary wires. Each output bit of a fixed $\F_2$-linear map is a fixed XOR of a subset of these $m_1 2^L$ input bits, computable by a balanced XOR tree of depth at most $\lceil \log(m_1 2^L) \rceil = L + \lceil \log m_1 \rceil$. Every $K$-linear map $K^{2u} \to K^u$ is in particular $\F_2$-linear with $m_1 = 2u \le 2^L$, giving depth at most $2L$. If a matrix $M \in \F_2^{2u \times 2u}$ has entries in $\F_2$, then $M$ acts independently on each of the $2^L$ basis coordinates, so each output bit is an XOR of at most $2u$ input bits, giving depth at most $\lceil \log(2u) \rceil \le L$.

\textup{(c)}~Writing $a = \sum_{\mu=1}^{2^L} a_\mu \eta_\mu$ and $b = \sum_{\nu=1}^{2^L} b_\nu \eta_\nu$ with $a_\mu, b_\nu \in \{0,1\}$, we have
\[
  ab = \sum_{\mu=1}^{2^L} \sum_{\nu=1}^{2^L} (a_\mu \wedge b_\nu)\, (\eta_\mu \eta_\nu).
\]
Expanding each fixed product $\eta_\mu \eta_\nu$ in the basis $(\eta_1,\dots,\eta_{2^L})$, every output coordinate of $ab$ is a fixed XOR of a subset of the $2^{2L}$ conjunctions $a_\mu \wedge b_\nu$. Computing all $2^{2L}$ conjunctions in parallel takes depth~$1$, and summing at most $2^{2L}$ bits in a balanced XOR tree takes depth at most $2L$, for total depth at most $2L + 1$.

\textup{(d)}~Arrange the $m$ factors as leaves of a balanced binary tree of height $\lceil \log m \rceil$. Each level uses~\textup{(c)} in depth at most $2L + 1$.
\end{proof}

\Cref{tab:notation} summarizes the principal notation used throughout the remainder of the paper.

\begin{table}[!htbp]
\centering
\caption{Summary of principal notation used across the paper.}
\label{tab:notation}
\smallskip
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Sec. \\
\midrule
$\cC$, $t$, $\xi$ & Input circuit, gate count ($t \ge 4$), primary input vector & \ref{sec:prelim} \\
$L, \ell$ & $L = \lceil \log t \rceil$, $\ell = \log L$ (binary logarithms) & \ref{sec:prelim} \\
$K$, $(\eta_1,\dots,\eta_{2^L})$ & Ambient field $\F_{2^{2^L}}$ and $\F_2$-basis with $\eta_1 = 1$ & \ref{sec:prelim} \\
$F \subseteq K$, $(e_1,\dots,e_{2u})$ & Subfield of binary dimension $2u$ and its $\F_2$-basis & \ref{sec:recycling} \\
$h$, $v \in \{1,\dots,h\}$, $r_v$ & Batch count, batch index, output bit count of batch $v$ & \ref{sec:recycling} \\
$x_v = f_v(\xi, x_{<v})$ & True binary outputs of batch $v$ and their $K$-polynomials & \ref{sec:recycling} \\
$\gamma$, $d \in \{1,\dots,s\}$, $W$ & Degree unit ($\deg \le 2^{\gamma d}$), reuse delay, total delay weight & \ref{sec:recycling} \\
$P, H, \Delta, \rho$ & Storage/phase budgets, batch depth, actual scheduled phases & \ref{sec:recycling} \\
$u, R$ & Power-of-two packet size, register bits $R = 2u\lceil 2P/u\rceil$ & \ref{sec:recycling} \\
$A, U, \psi_\iota(\zeta), M_\lambda$ & Packing/unpacking matrices, additive polys, division by $\lambda$ & \ref{sec:recycling} \\
$\blambda, \tau, Q_v, \Phi_v$ & Scalars in $(F^\times)^h$, register in $\{0,1\}^R$, suffix poly, step map & \ref{sec:recycling} \\
$n, \alpha, G = 2^\alpha, z$ & Gate interval size, integer log-scale, scale factor, wire length & \ref{sec:interval}, \ref{sec:schedule} \\
$\beta, k = 2^\beta, \cM, \omega_\inn$ & Wire-band exponent, inner length, marked gates, inner offset & \ref{sec:interval} \\
$J = \log s$, $B$, $q$, $d_i$, $\omega$ & Max stage ($J{+}1$ stages), outer length, interval, delay, outer offset & \ref{sec:schedule} \\
\bottomrule
\end{tabular}
\end{table}

\section{Single-Field Recycling with Heterogeneous Delays}
\label{sec:recycling}

We first formalize the delayed-batch computation model and prove a self-contained, non-asymptotic recycling lemma. Giving explicit non-asymptotic hypotheses eliminates any circularity between the delay-weight constant and the packet size, and immediately guarantees uniform absolute constants when the lemma is invoked across varying subcircuit scales in \Cref{sec:interval,sec:schedule}.

\paragraph{Delayed-batch computations.}
Fix $t \ge 4$, $L = \lceil \log t \rceil$, and $K = \F_{2^{2^L}}$. A \emph{delayed-batch computation} consists of $h \ge 1$ ordered batches $v = 1, \dots, h$, where batch $v$ outputs $r_v \ge 0$ bits. On a binary input $\xi \in \{0,1\}^N$, the true binary output vectors $x_v \in \{0,1\}^{r_v}$ satisfy
\[
  x_v = f_v(\xi, x_1, \dots, x_{v-1}), \qquad 1 \le v \le h,
\]
where $f_v = (f_{v,1}, \dots, f_{v,r_v})$ is a tuple of polynomials over $K$ agreeing with the true binary vector $x_v$ on every true binary execution (we abbreviate $x_{<v} := (x_1,\dots,x_{v-1})$ and $x_{\le v} := (x_1,\dots,x_v)$). Fix a real degree-scaling unit $\gamma \ge 1$ and an integer maximum delay $s \ge 1$. Each output bit $(v, \iota)$ ($1 \le \iota \le r_v$) is assigned an integer \emph{delay} $d_{v,\iota} \in \{1,\dots,s\}$ such that its polynomial $f_{v,\iota}$ has formal total degree at most $2^{\gamma d_{v,\iota}}$. The delay governs only when the storage slot holding $(v,\iota)$ may be overwritten; the output bit itself is immediately available to all subsequent batches $v' > v$. Let
\[
  W := \sum_{v=1}^h \sum_{\iota=1}^{r_v} d_{v,\iota}
\]
denote the \emph{total delay weight}, counting each output bit once per occurrence.

\begin{lemma}[Single-Field Recycling Lemma]
\label{lem:recycling}
Fix $t \ge 4$, $L = \lceil \log t \rceil$, $K = \F_{2^{2^L}}$, real parameters $\gamma \ge 1$, $H \ge 1$, $P \le t$, $C_W \ge 1$, and an integer $s \ge 1$. Set $C := C_W + 5$, and let $u$ be the least power of two satisfying $u \ge C\gamma H$. Consider a delayed-batch computation of $h$ batches over $K$ with degree unit $\gamma$, maximum delay $s$, and total delay weight $W$, and suppose that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
  \item $W \le C_W P H$;
  \item $h u s \le P H$;
  \item $u \le P/2$ and $2u \le 2^L$;
  \item $L + 3 \le \gamma H$ and $s + 1 \le H$;
  \item every batch contains $r_v \le P - u$ output bits;
  \item for every batch $v$, the vector $f_v$ can be evaluated on arbitrary $K$-inputs in binary depth at most $\Delta$.
\end{enumerate}
Then any designated output bit $(v_\out, \iota_*)$ (with $1 \le v_\out \le h$ and $1 \le \iota_* \le r_{v_\out}$) admits a polynomial extension over $K$ of formal degree at most $2^u \le 2^{2C\gamma H}$ that can be evaluated on arbitrary $K$-inputs in binary depth at most
\begin{equation}
\label{eq:recycling-depth-explicit}
\begin{aligned}
  5P + 2uh + (C_W + 2)H(\Delta + 3L + 1) &+ (2L + 1)(L + 3) + 1 \\
  &= O\big(P + uh + C_W H(\Delta + L) + L^2\big),
\end{aligned}
\end{equation}
where the implicit constant in $O(\cdot)$ is absolute. In particular, when $C_W = O(1)$ and $uh = O(P)$, the binary depth is $O\big(P + H(\Delta + L^2)\big)$.
\end{lemma}

\begin{proof}
We first discard any empty batches ($r_v = 0$) and reindex the remaining batches in order. Removing empty batches cannot affect the designated output bit (since $r_{v_\out} \ge 1$), leaves $W$ unchanged, only decreases $h$, and preserves hypotheses~\textup{(i)}--\textup{(vi)}. We therefore assume $r_v \ge 1$ for every $v \in \{1,\dots,h\}$. The proof proceeds in five steps.

\medskip
\noindent\textbf{Step 1: Delay-aware packetization and greedy scheduling.}
Within each batch $v$, sort the outputs by nonincreasing delay. Use this order throughout, permuting $f_v$, the inputs to later batches, and the designated output index consistently. Partition the sorted outputs into packets of $u$ bits and pad the last packet with zeros if necessary. A packet's delay $d_\pkt$ is the delay of its first bit, hence the maximum delay in the packet. Every entry, including any padding, has degree at most $2^{\gamma d_\pkt}$.

Define the \emph{cost} of a packet to be $u\,d_\pkt$. Within batch $v$, let the packets have delays $d^{(1)} \ge d^{(2)} \ge \dots \ge d^{(p_v)}$. For each $a \ge 2$, every one of the $u$ real bits in packet $a - 1$ has delay at least $d^{(a)}$, so the cost $u\,d^{(a)}$ of packet $a$ is at most the sum of the original delays in packet $a - 1$. The first packet of batch $v$ has cost $u\,d^{(1)} \le us$. Summing over all packets and all batches and applying~\textup{(i)} and~\textup{(ii)} yields a total packet cost of
\[
  W_\pack := \sum_{\text{packets}} u\,d_\pkt \le W + hus \le (C_W + 1)PH.
\]

Allocate $\lceil 2P/u \rceil$ storage \emph{slots}, each holding one $u$-bit packet (so total capacity is $u\lceil 2P/u \rceil \ge 2P$ bits). We schedule the batches in order $v = 1, \dots, h$ into phases $j = 1, 2, \dots, \rho$ greedily, starting at phase $j = 1$: if the number of slots available in the current phase $j$ is at least the number of packets $p_v$ of batch $v$, assign batch $v$ to $p_v$ distinct available slots in phase $j$; otherwise increment $j$ by~$1$ and repeat until batch $v$ fits. A slot assigned in phase $j$ to a packet of delay $d_\pkt$ is occupied during phases $j, j+1, \dots, j + d_\pkt - 1$ and next becomes available in phase $j + d_\pkt$.

By~\textup{(v)}, every batch has padded bit size $u p_v \le r_v + (u - 1) \le P - 1 < P$, so every batch easily fits in an empty phase and the greedy algorithm terminates in some finite number $\rho \ge 1$ of phases. Moreover, for every phase $j \in \{1, \dots, \rho - 1\}$, the scheduler advances past phase $j$ only when some batch fails to fit, meaning that fewer than $P$ bits of slot capacity remain free in phase $j$; hence strictly more than $2P - P = P$ bits of capacity are occupied during phase $j$. Because each packet of delay $d_\pkt$ occupies $u$ bits in exactly $d_\pkt$ phases, summing occupied capacity over phases $1, \dots, \rho - 1$ yields
\[
  (\rho - 1)P < W_\pack \le (C_W + 1)PH,
\]
and therefore $\rho - 1 < (C_W + 1)H$. Using $H \ge 1$ and $s \le H - 1$ from~\textup{(iv)}, we obtain
\begin{equation}
\label{eq:phase-bound}
  \rho \le (C_W + 2)H \qquad\text{and}\qquad \rho - 1 + s < (C_W + 2)H.
\end{equation}
Note that batches assigned to the same phase occupy pairwise disjoint sets of slots, and the phase assignment $\pi(v) \in \{1,\dots,\rho\}$ is nondecreasing in $v$.

\medskip
\noindent\textbf{Step 2: Subfield packing and linear unpacking.}
Since $u$ is a power of two and $2u \le 2^L$ by~\textup{(iii)}, the ambient field $K = \F_{2^{2^L}}$ contains a subfield $F \subseteq K$ of binary dimension $2u$. Fix an $\F_2$-basis $(e_1, \dots, e_{2u})$ of $F$. Each of the $\lceil 2P/u \rceil$ slots will hold an element of $F$ represented by $2u$ coordinates in this basis, giving
\[
  R := 2u\lceil 2P/u \rceil
\]
register coordinates in total. By~\textup{(iii)}, $u \le P/2$, so
\begin{equation}
\label{eq:R-bound}
  R \le 2u\!\left(\frac{2P}{u} + 1\right) = 4P + 2u \le 5P \le 5t,
  \quad\text{hence}\quad
  R + 1 \le 5t + 1 < 8 \cdot 2^L = 2^{L+3}.
\end{equation}

Define the packing matrix $A := \binom{I_u}{0} \in \F_2^{2u \times u}$, which appends $u$ zeros to a $u$-element vector. Next, for each $\iota \in \{1,\dots,u\}$, we construct an additive polynomial over $F$ of the form
\[
  \psi_\iota(\zeta) = \sum_{j=0}^{u-1} c_{\iota,j}\,\zeta^{2^j}, \qquad c_{\iota,j} \in F,
\]
satisfying the $u$ linear conditions
\begin{equation}
\label{eq:psi-interp}
  \psi_\iota(e_\nu) = [\iota = \nu] \qquad (1 \le \nu \le u).
\end{equation}
The $u \times u$ Moore coefficient matrix $\big(e_\nu^{2^j}\big)_{1 \le \nu \le u,\, 0 \le j \le u-1}$ over $F$ is invertible: any polynomial $\psi(\zeta) = \sum_{j=0}^{u-1} c_j \zeta^{2^j}$ in its kernel is $\F_2$-linear (since $\operatorname{char} F = 2$) and vanishes on all $e_1,\dots,e_u$, hence vanishes on their $2^u$-element $\F_2$-span; as $\deg \psi \le 2^{u-1} < 2^u$, we must have $\psi \equiv 0$. Thus each $\psi_\iota$ exists and is unique.

Define the $u \times 2u$ matrix $U \in F^{u \times 2u}$ over $F$ by
\[
  U_{\iota,\nu} := \psi_\iota(e_\nu) \qquad (1 \le \iota \le u,\; 1 \le \nu \le 2u).
\]
By~\eqref{eq:psi-interp}, $U A = I_u$. For any \emph{binary} slot vector $\tau_\sigma \in \{0,1\}^{2u}$ representing $\hat{\tau}_\sigma = \sum_{\nu=1}^{2u} \tau_{\sigma,\nu} e_\nu \in F$, the $\F_2$-linearity of $\psi_\iota$ implies
\begin{equation}
\label{eq:U-binary}
  (U \tau_\sigma)_\iota = \sum_{\nu=1}^{2u} \psi_\iota(e_\nu)\,\tau_{\sigma,\nu} = \psi_\iota(\hat{\tau}_\sigma) \qquad (1 \le \iota \le u).
\end{equation}
On arbitrary $K$-valued coordinate vectors $T_\sigma \in K^{2u}$, however, we always apply the fixed $K$-linear matrix multiplication $U T_\sigma \in K^u$ (never nonlinear field powers). Finally, for every nonzero scalar $\lambda \in F^\times$, let $M_\lambda \in \F_2^{2u \times 2u}$ be the binary matrix representing division by $\lambda$ in $F$ with respect to the basis $(e_1,\dots,e_{2u})$. All three matrices $A$, $U$, and $M_\lambda$ act linearly on $K$-valued coordinate vectors, packetwise across the slots assigned to a batch.

\medskip
\noindent\textbf{Step 3: Suffix polynomials, phase-parallel evaluation, and degree bound.}
Fix a scalar tuple $\blambda = (\lambda_1, \dots, \lambda_h) \in (F^\times)^h$. Introduce formal commuting indeterminates: $T = (T_1,\dots,T_R)$ for the register coordinates, $\xi = (\xi_1,\dots,\xi_N)$ for the primary inputs, and $X = (X_1,\dots,X_h)$ with $X_v = (X_{v,1},\dots,X_{v,r_v})$ for the batch outputs. Write $T_v$ for the subvector of $T$ consisting of the $2u p_v$ coordinates in the slots assigned to batch $v$, listed in packet order, and write $\tilde{f}_v(\xi, X_{<v})$ for $f_v(\xi, X_{<v})$ zero-padded to length $u p_v$.

Start from the terminal polynomial
\[
  Q_h(T, \xi, X_{\le h}) := X_{v_\out, \iota_*} \prod_{\nu=1}^R (1 + T_\nu) \in K[T, \xi, X_{\le h}].
\]
For each $v \in \{1,\dots,h\}$, let $\Phi_v$ be the $K$-algebra homomorphism from $K[T,\xi,X_{\le v}]$ to $K[T,\xi,X_{<v}]$ given by the simultaneous substitutions
\begin{equation}
\label{eq:phi-def}
  X_v \longmapsto (U T_v)_\real, \qquad
  T_v \longmapsto M_{\lambda_v}\big(T_v + A \tilde{f}_v(\xi, X_{<v})\big),
\end{equation}
with $\xi$, $X_{<v}$, and all other register coordinates fixed. Here $(U T_v)_\real$ applies $U$ packetwise to $T_v$ and discards the padded entries of the last packet. Define the \emph{suffix polynomials} $Q_v \in K[T, \xi, X_{\le v}]$ backward for $v = h-1, \dots, 0$ by
\[
  Q_{v-1} := \Phi_v(Q_v) \qquad (1 \le v \le h).
\]
In particular, $Q_0 = (\Phi_1 \circ \dots \circ \Phi_h)(Q_h) \in K[T, \xi]$ depends only on $(T, \xi)$ (and the fixed tuple $\blambda$; when we wish to emphasize $\blambda$, we write $Q_0^{(\blambda)}$).

We now observe that sequential backward substitution agrees identically with forward phase-parallel evaluation. Consider any phase $j \in \{1,\dots,\rho\}$, and let $v_1 < v_2 < \dots < v_m$ be the batches assigned to phase $j$. Because the slot subvectors $T_{v_1}, \dots, T_{v_m}$ are pairwise disjoint, $\Phi_{v_b}$ fixes $T_{v_a}$ for every $b \neq a$. Tracking each variable under the composition $\Phi_{v_1} \circ \dots \circ \Phi_{v_m}$ therefore gives, for every $a \in \{1,\dots,m\}$:
\begin{align*}
  (\Phi_{v_1} \circ \dots \circ \Phi_{v_m})(X_{v_a}) &= (U T_{v_a})_\real, \\
  (\Phi_{v_1} \circ \dots \circ \Phi_{v_m})(T_{v_a}) &= M_{\lambda_{v_a}}\!\Big(T_{v_a} + A \tilde{f}_{v_a}\big(\xi, X_{<v_1}, (U T_{v_1})_\real, \dots, (U T_{v_{a-1}})_\real\big)\Big),
\end{align*}
while $\xi$, $X_{<v_1}$, and all slots outside phase $j$ remain fixed. Hence, in forward evaluation of phase $j$, all reads $Y_{v_a} := (U T_{v_a})_\real$ depend only on the entering register and can be computed in parallel; next, all batch evaluations $\tilde{f}_{v_a}(\xi, Y_{<v_a})$ use only already-available reads (including $Y_{v_1},\dots,Y_{v_{a-1}}$ just read from the entering register) and can be evaluated in parallel; finally, all slot writes $T_{v_a} \leftarrow M_{\lambda_{v_a}}(T_{v_a} + A \tilde{f}_{v_a}(\xi, Y_{<v_a}))$ act on disjoint slots and execute in parallel. Iterating over phases $j = 1,\dots,\rho$ forward from $T^{(0)} = T$ produces the terminal read $Y_{v_\out,\iota_*}$ and final register $T^\fin$ such that $Y_{v_\out,\iota_*}\prod_{\nu=1}^R (1 + T^\fin_\nu)$ equals $Q_0(T,\xi)$ identically in $K[T,\xi]$. Likewise, for any $v \in \{0,\dots,h\}$, $Q_v(T, \xi, X_{\le v})$ is obtained by running the forward suffix from batch $v + 1$ through batch $h$ starting from formal variables $(T, \xi, X_{\le v})$.

We bound the formal total degree of every suffix polynomial $Q_v$ by a per-slot induction over the phases $j = 1, \dots, \rho$. Fix $v \in \{0,\dots,h\}$. We claim that at the start of phase $j$ in the forward suffix from batch $v+1$:
\begin{quote}
\emph{Every coordinate of every slot that is available in phase $j$ is a polynomial in $(T, \xi, X_{\le v})$ of total degree at most $2^{\gamma(j-1)}$.}
\end{quote}
At the entry to the suffix, every coordinate of $T$, $\xi$, and $X_{\le v}$ has total degree $1 \le 2^{\gamma(j-1)}$ for all $j \ge 1$, so any slot not yet overwritten during the suffix satisfies the claim automatically (including all slots in the first phase touched by the suffix, even when the suffix starts midway through a phase). Now assume the claim holds at phase $j$, and let $w > v$ be any batch scheduled in phase $j$. Every slot assigned to $w$ is available at phase $j$, so by the induction hypothesis and the linearity of $U$, every read coordinate in $Y_w = (U T_w)_\real$ has degree at most $2^{\gamma(j-1)}$. The same bound holds for every earlier read $Y_{w'}$ ($v < w' < w$, since $\pi(w') \le j$) and for every entering variable in $\xi$ and $X_{\le v}$ (degree $1$). Consider any packet of batch $w$ with packet delay $d_\pkt \in \{1,\dots,s\}$. Each coordinate of $\tilde{f}_w$ in this packet has formal degree at most $2^{\gamma d_\pkt}$ in its arguments, so after substituting $(\xi, X_{\le v}, Y_{v+1}, \dots, Y_{w-1})$, its total degree is at most
\[
  2^{\gamma d_\pkt} \cdot 2^{\gamma(j-1)} = 2^{\gamma(j - 1 + d_\pkt)}.
\]
Since the entering coordinates of that slot have degree at most $2^{\gamma(j-1)} \le 2^{\gamma(j-1+d_\pkt)}$ and $A, M_{\lambda_w}$ are linear, the updated slot coordinates written in phase $j$ have total degree at most $2^{\gamma(j-1+d_\pkt)}$. Because this slot cannot become available again until some phase $j' \ge j + d_\pkt$, where $j - 1 + d_\pkt \le j' - 1$, the induction continues cleanly to every future phase.

After the final phase $\rho$, every register coordinate $T^\fin_\nu$ either was never written (degree~$1$) or was last written in some phase $j \le \rho$ with delay $d_\pkt \le s$, so $\deg T^\fin_\nu \le 2^{\gamma(\rho - 1 + s)}$. The designated factor $Y_{v_\out,\iota_*}$ (or $X_{v_\out,\iota_*}$ if $v_\out \le v$) has degree at most $2^{\gamma(\rho-1)} \le 2^{\gamma(\rho-1+s)}$. Multiplying these $R + 1$ factors and invoking~\eqref{eq:phase-bound}, \eqref{eq:R-bound}, and~\textup{(iv)} ($L + 3 \le \gamma H$), we conclude that for every $v \in \{0,\dots,h\}$ and every $\blambda \in (F^\times)^h$,
\begin{equation}
\label{eq:Qv-degree}
  \deg Q_v \le (R + 1)\, 2^{\gamma(\rho - 1 + s)}
  < 2^{L + 3} \cdot 2^{\gamma(C_W + 2)H}
  \le 2^{(C_W + 3)\gamma H}
  < 2^{C\gamma H}
  \le 2^u.
\end{equation}

\medskip
\noindent\textbf{Step 4: Finite-field cancellation and binary register bijection.}
Fix any binary primary input $\xi \in \{0,1\}^N$ (with true batch values $x_1, \dots, x_h$) and fix any suffix scalars $\lambda_{v+1}, \dots, \lambda_h \in F^\times$. We claim that for every $v \in \{1,\dots,h\}$,
\begin{equation}
\label{eq:cancellation}
  \sum_{\tau \in \{0,1\}^R} Q_v(\tau, \xi, x_{\le v})
  =
  \sum_{\lambda_v \in F^\times} \sum_{\tau' \in \{0,1\}^R} Q_{v-1}(\tau', \xi, x_{<v}).
\end{equation}

To prove~\eqref{eq:cancellation}, fix $\tau \in \{0,1\}^R$, and let $S_v$ be the set of slots assigned to batch $v$. For each slot $\sigma \in S_v$, let $(\tilde{x}_v)_\sigma \in \{0,1\}^u$ be the $\sigma$-th packet of the zero-padded true output vector $\tilde{x}_v$, let $\hat{x}_\sigma := \sum_{\iota=1}^u (\tilde{x}_v)_{\sigma,\iota} e_\iota \in F$ be the field element represented by $A(\tilde{x}_v)_\sigma$, and let $\hat{\tau}_\sigma := \sum_{\nu=1}^{2u} \tau_{\sigma,\nu} e_\nu \in F$ be the field element represented by the binary slot vector $\tau_\sigma \in \{0,1\}^{2u}$. Let $g_\tau(\zeta) \in K[\zeta]$ be the univariate polynomial obtained from $Q_v(\tau, \xi, x_{<v}, X_v)$ by substituting $\psi_\iota(\hat{x}_\sigma + \zeta\hat{\tau}_\sigma)$ for each real coordinate $X_{v,(\sigma,\iota)}$ of $X_v$, using the \emph{same} indeterminate $\zeta$ across every slot $\sigma \in S_v$.

At $\zeta = 0$, the $\F_2$-linearity of $\psi_\iota$ and~\eqref{eq:psi-interp} give $\psi_\iota(\hat{x}_\sigma) = (\tilde{x}_v)_{\sigma,\iota} = (x_v)_{\sigma,\iota}$, so
\[
  g_\tau(0) = Q_v(\tau, \xi, x_{\le v}).
\]
Since each $\psi_\iota(\hat{x}_\sigma + \zeta\hat{\tau}_\sigma)$ has degree at most $2^{u-1}$ in $\zeta$, \eqref{eq:Qv-degree} implies
\[
  \deg_\zeta g_\tau \le (\deg Q_v) \cdot 2^{u-1} \le 2^u \cdot 2^{u-1} = 2^{2u-1} < 2^{2u} - 1 = |F| - 1.
\]
Write $g_\tau(\zeta) = \sum_{m=0}^{|F|-2} \kappa_m \zeta^m$ with coefficients $\kappa_m \in K$. In characteristic~$2$, $|F^\times| = 2^{2u} - 1$ is odd, so $\sum_{\lambda \in F^\times} 1 = 1$. For every $1 \le m \le |F| - 2$, the polynomial $\zeta^m - 1$ has at most $m < |F^\times|$ roots in $F^\times$, so there exists $\zeta_0 \in F^\times$ with $\zeta_0^m \neq 1$; multiplying the summation set $F^\times$ by $\zeta_0$ permutes $F^\times$, giving $(\zeta_0^m - 1)\sum_{\lambda \in F^\times} \lambda^m = 0$ and hence $\sum_{\lambda \in F^\times} \lambda^m = 0$. Because this vanishing holds term-by-term for arbitrary coefficients $\kappa_m \in K$ (not only those in $F$), we obtain
\[
  \sum_{\lambda_v \in F^\times} g_\tau(\lambda_v) = \kappa_0 = g_\tau(0) = Q_v(\tau, \xi, x_{\le v}).
\]

Summing over $\tau \in \{0,1\}^R$ and exchanging the two sums yields
\[
  \sum_{\tau \in \{0,1\}^R} Q_v(\tau, \xi, x_{\le v})
  =
  \sum_{\lambda_v \in F^\times} \sum_{\tau \in \{0,1\}^R} g_\tau(\lambda_v).
\]
For each fixed $\lambda_v \in F^\times$, define $\tau' \in \{0,1\}^R$ from $\tau \in \{0,1\}^R$ by setting $\tau'_\sigma := \tau_\sigma$ for every slot $\sigma \notin S_v$, and letting $\tau'_\sigma \in \{0,1\}^{2u}$ be the binary coordinate vector in the basis $(e_1,\dots,e_{2u})$ of the element
\[
  \hat{\tau}'_\sigma := \hat{x}_\sigma + \lambda_v \hat{\tau}_\sigma \in F \qquad (\sigma \in S_v).
\]
Since $\lambda_v \neq 0$, the affine map $\hat{\tau}_\sigma \mapsto \hat{x}_\sigma + \lambda_v \hat{\tau}_\sigma$ is a bijection on $F$, so $\tau \mapsto \tau'$ is a bijection on $\{0,1\}^R$. Let us evaluate $Q_{v-1}(\tau', \xi, x_{<v}) = (\Phi_v Q_v)(\tau', \xi, x_{<v})$ using~\eqref{eq:phi-def}:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item Because $\tau'_\sigma \in \{0,1\}^{2u}$ is a binary vector, \eqref{eq:U-binary} gives $(U\tau'_\sigma)_\iota = \psi_\iota(\hat{\tau}'_\sigma) = \psi_\iota(\hat{x}_\sigma + \lambda_v\hat{\tau}_\sigma)$ for every real coordinate $(\sigma,\iota)$ of batch $v$.
  \item Because $(\xi, x_{<v})$ are the true binary values, $\tilde{f}_v(\xi, x_{<v}) = \tilde{x}_v$ (including padded zeros), so $A(\tilde{f}_v(\xi, x_{<v}))_\sigma$ represents $\hat{x}_\sigma$. In characteristic~$2$, $\tau'_\sigma + A(\tilde{f}_v(\xi,x_{<v}))_\sigma$ represents $\hat{\tau}'_\sigma + \hat{x}_\sigma = \lambda_v \hat{\tau}_\sigma$, and applying $M_{\lambda_v}$ divides by $\lambda_v$, recovering the binary coordinate vector $\tau_\sigma$ of $\hat{\tau}_\sigma$.
  \item All slots outside $S_v$ satisfy $\tau'_\sigma = \tau_\sigma$.
\end{itemize}
Therefore $Q_{v-1}(\tau', \xi, x_{<v}) = g_\tau(\lambda_v)$ for every $\tau \in \{0,1\}^R$. Reindexing the inner sum along the bijection $\tau \leftrightarrow \tau'$ establishes~\eqref{eq:cancellation}. In particular, the register is binary at the reindexing step. Between steps we allow arbitrary $K$-valued coordinates, on which $U$ acts linearly.

At $v = h$, the product $\prod_{\nu=1}^R (1 + \tau_\nu)$ equals $1$ if $\tau = 0^R$ and $0$ for every other $\tau \in \{0,1\}^R$, so $\sum_{\tau \in \{0,1\}^R} Q_h(\tau, \xi, x_{\le h}) = (x_{v_\out})_{\iota_*}$. Iterating~\eqref{eq:cancellation} from $v = h$ down to $v = 1$ gives, for every binary input $\xi \in \{0,1\}^N$,
\begin{equation}
\label{eq:recycling-poly}
  (x_{v_\out})_{\iota_*}
  =
  \sum_{\blambda \in (F^\times)^h} \sum_{\tau \in \{0,1\}^R} Q_0^{(\blambda)}(\tau, \xi).
\end{equation}
Leaving $\xi$ as formal $K$-valued inputs, the right-hand side of~\eqref{eq:recycling-poly} is a polynomial extension of $(x_{v_\out})_{\iota_*}$ over $K$. By~\eqref{eq:Qv-degree} and the choice of $u$ as the least power of two $\ge C\gamma H$, its formal degree is at most $2^u \le 2^{2C\gamma H}$.

\medskip
\noindent\textbf{Step 5: Binary evaluation depth.}
We evaluate all summands $Q_0^{(\blambda)}(\tau, \xi)$ in parallel and XOR them coordinatewise over $K$. For each fixed $(\blambda, \tau) \in (F^\times)^h \times \{0,1\}^R$, the forward phase-parallel circuit executes $\rho \le (C_W + 2)H$ phases. In each phase:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item Reading $Y_v = (U T_v)_\real$ in parallel across all slots of the phase applies the fixed $K$-linear map $U \colon K^{2u} \to K^u$ per slot; by \Cref{prop:field-depth}\textup{(b)} and $2u \le 2^L$, this takes binary depth at most $2L$.
  \item Evaluating $f_v(\xi, Y_{<v})$ in parallel across all batches in the phase takes depth at most $\Delta$ by~\textup{(vi)}.
  \item Updating $T_v \leftarrow M_{\lambda_v}(T_v + A\tilde{f}_v(\xi, Y_{<v}))$ in parallel performs one coordinatewise XOR (depth~$1$) followed by the fixed binary matrix $M_{\lambda_v} \in \F_2^{2u \times 2u}$ per slot, taking depth at most $1 + L$ by \Cref{prop:field-depth}\textup{(b)}.
\end{itemize}
Thus all $\rho$ phases together take depth at most $(C_W + 2)H(\Delta + 3L + 1)$. After phase $\rho$, forming $1 + T^\fin_\nu$ for all $\nu$ in parallel takes depth~$1$ (\Cref{prop:field-depth}\textup{(a)}), and multiplying the $R + 1 < 2^{L+3}$ resulting elements of $K$ (including $Y_{v_\out,\iota_*}$) in a balanced binary tree takes depth at most $(2L + 1)(L + 3)$ by \Cref{prop:field-depth}\textup{(d)}. Finally, the outer sum in~\eqref{eq:recycling-poly} has $|F^\times|^h \cdot 2^R < 2^{2uh + R}$ terms, so by \Cref{prop:field-depth}\textup{(a)} and~\eqref{eq:R-bound}, summing them takes binary depth at most $R + 2uh \le 5P + 2uh$. Adding the three stages gives the explicit bound~\eqref{eq:recycling-depth-explicit}.
\end{proof}

\begin{remark}[Single-level warm-up]
\label{rem:warmup}
Even without variable delays or wire-length averaging, a single application of \Cref{lem:recycling} already improves Note~160's $O(t^{3/4}\log^2 t)$ bound to $O(t^{3/4}\log^{1/4} t)$. Partition the $t$ gates into $h = \lceil t/b \rceil$ consecutive blocks of at most $b$ gates, and represent each block by its multilinear truth-table polynomials on its at most $2b$ incoming wires (as in~\eqref{eq:truth-table-poly} below), which have degree at most $2b$, delay~$1$ ($s=1$), and binary evaluation depth $\Delta = O(b + L\log b)$. Taking $\gamma = \log(2b) = \Theta(\log t)$, $P = \lceil t/H \rceil$, and $b = \Theta(H^2\log t)$ (with a large enough constant so $uh \le P$) gives $u = \Theta(H\log t)$ and $W = t \le PH$; \Cref{lem:recycling} then yields depth $O(t/H + Hb) = O(t/H + H^3\log t)$, which balances at $H = (t/\log t)^{1/4}$ to $O(t^{3/4}\log^{1/4} t)$ (with $b = \Theta(\sqrt{t\log t}) \ll P$). Breaking the $t^{3/4}$ barrier is what uses heterogeneous delays and nested wire-length averaging in \Cref{sec:interval,sec:schedule}.
\end{remark}

\section{Variable-Degree Polynomial Extension for a Gate Interval}
\label{sec:interval}

We now use \Cref{lem:recycling} to construct a depth-efficient, variable-degree polynomial extension for any subcircuit of $n \in [2^{L/3}, 2^{2L/3}]$ consecutive gates, parameterized by an integer log-scale $\alpha \in [L^{1/4}, 2\sqrt{L}]$. Crucially, the constants $C_1, C_2$ and threshold $t_0$ below are \emph{absolute}---independent of $n$, $\alpha$, and the subcircuit---allowing \Cref{sec:schedule} to invoke \Cref{lem:interval} simultaneously across all stages of the outer schedule.

\begin{lemma}[Variable-Degree Interval Extension]
\label{lem:interval}
There exist absolute constants $C_1, C_2 \ge 1$ and $t_0 \ge 16$ such that the following holds for every $t \ge t_0$. Put $L = \lceil \log t \rceil$, $\ell = \log L$, and $K = \F_{2^{2^L}}$. Let $n$ and $\alpha$ be integers satisfying
\[
  2^{L/3} \le n \le 2^{2L/3}, \qquad L^{1/4} \le \alpha \le 2\sqrt{L},
\]
and set $G := 2^\alpha$. Consider any subcircuit of $n$ fan-in-at-most-two gates ordered topologically as $1, \dots, n$, with all wires entering the subcircuit from outside treated as formal inputs. Then every gate output of the subcircuit admits a polynomial extension over $K$ of formal degree at most $2^{C_1 G}$ that can be evaluated on arbitrary $K$-inputs in binary depth at most
\begin{equation}
\label{eq:interval-bound}
  C_2 \frac{n\alpha}{G\ell}.
\end{equation}
\end{lemma}

\begin{proof}
We assume $t \ge t_0$ for a sufficiently large absolute constant $t_0$ so that all uniform asymptotic inequalities in $L$ noted below hold simultaneously for all admissible $(n, \alpha)$.

\medskip
\noindent\textbf{Step 1: Wire-length band averaging.}
Consider the integer band exponents $\beta \in \{3\alpha, 6\alpha, 9\alpha, \dots\}$ with $\beta \le L/16$. The number of such exponents is $N_\beta := \lfloor L/(48\alpha) \rfloor$. Since $\alpha \le 2\sqrt{L}$, we have $N_\beta + 1 > L/(48\alpha) \ge \sqrt{L}/96$, so
\[
  \sum_{\beta} \frac{1}{\beta}
  = \frac{1}{3\alpha} \sum_{j=1}^{N_\beta} \frac{1}{j}
  \ge \frac{1}{3\alpha} \ln(N_\beta + 1)
  \ge \frac{1}{3\alpha}\!\left(\frac{\ln 2}{2}\,\ell - \ln 96\right)
  \ge \frac{\ell}{12\alpha}
\]
for $t \ge t_0$ (as $\frac{\ln 2}{2} > \frac{1}{4}$).

Define the \emph{length} of an internal wire $(w_1, w_2)$ ($1 \le w_1 < w_2 \le n$) to be $w_2 - w_1$. For each $\beta$, let $E_\beta$ be the number of internal wire occurrences whose length lies in the half-open band $[2^{\beta - \alpha}, 2^{\beta + 2\alpha})$. Since consecutive bands meet at $2^{\beta + 2\alpha} = 2^{(\beta + 3\alpha) - \alpha}$, the bands are pairwise disjoint. Because each of the $n$ gates has fan-in at most $2$, there are at most $2n$ internal wire occurrences in total, so $\sum_\beta E_\beta \le 2n$. By averaging against the weights $1/\beta$, there exists a $\beta \in \{3\alpha, 6\alpha, \dots\} \cap [3\alpha, L/16]$ such that
\begin{equation}
\label{eq:band-choice}
  E_\beta \le \frac{2n}{\beta \sum_{\beta'} 1/\beta'} \le \frac{24 n\alpha}{\ell\beta}.
\end{equation}
Fix this $\beta$ and put $k := 2^\beta$. Note that $3\alpha \le \beta \le L/16$ implies $G^3 \le k \le 2^{L/16}$.

\medskip
\noindent\textbf{Step 2: Random offset and sparse marking.}
Choose an offset $\omega_\inn \in \{0, 1, \dots, k-1\}$ uniformly at random. Partition the gates $\{1, \dots, n\}$ into intervals of length at most $k$ by assigning gate $w$ to interval index $\lfloor (w - 1 + \omega_\inn)/k \rfloor$ (allowing the first and last intervals to be truncated). As $w - 1 + \omega_\inn$ ranges from $\omega_\inn$ to $n - 1 + \omega_\inn$, the number of nonempty intervals is
\[
  1 + \left\lfloor \frac{n - 1 + \omega_\inn}{k} \right\rfloor
  \le 1 + \left\lfloor \frac{n + k - 2}{k} \right\rfloor
  \le \frac{n}{k} + 2.
\]
Group consecutive intervals into \emph{chunks} of $G^2$ intervals each (chunk $c \ge 0$ comprises intervals $c G^2, \dots, (c+1)G^2 - 1$, allowing the final chunk to be shorter). Since $G \ge 2$, the number of nonempty chunks is at most
\[
  \left\lceil \frac{n/k + 2}{G^2} \right\rceil
  \le \frac{n}{k G^2} + \frac{2}{G^2} + 1
  \le \frac{n}{k G^2} + 2.
\]

Let $\cM \subseteq \{1,\dots,n\}$ be the set of \emph{marked} gates: mark a gate $w$ if it is the source of at least one internal wire $(w, w')$ whose endpoints lie in \emph{distinct intervals of the same chunk}. Consider any internal wire $(w, w')$ of length $z = w' - w$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item If $z \ge k G^2$, then $w$ and $w'$ cannot lie in the same chunk (whose gate indices span strictly less than $k G^2$), so the wire never causes a mark.
  \item If $z \in [k/G, k G^2) = [2^{\beta-\alpha}, 2^{\beta+2\alpha})$, the wire lies in band $\beta$ and causes at most $1$ mark; there are $E_\beta$ such wires.
  \item If $z < k/G$, the wire crosses an interval boundary if and only if $(w - 1 + \omega_\inn) \bmod k \in \{k - z, \dots, k - 1\}$. Under uniform $\omega_\inn \in \{0,\dots,k-1\}$, this occurs with probability $z/k < 1/G$.
\end{itemize}
Summing over all at most $2n$ internal wire occurrences and using~\eqref{eq:band-choice}, we obtain
\[
  \E[|\cM|] \le E_\beta + \frac{2n}{G} \le \frac{24 n\alpha}{\ell\beta} + \frac{2n}{G}.
\]
Since $\beta \le L/16$ and $G \ge 2^{L^{1/4}}$, the ratio $\frac{\ell\beta}{\alpha G} \le \frac{\ell L}{16 L^{1/4} 2^{L^{1/4}}}$ vanishes uniformly as $L \to \infty$, so $2n/G \le n\alpha/(\ell\beta)$ for $t \ge t_0$. Hence there exists a fixed offset $\omega_\inn \in \{0,\dots,k-1\}$ achieving
\begin{equation}
\label{eq:mark-bound}
  |\cM| \le \frac{25 n\alpha}{\ell\beta}.
\end{equation}
Fix this offset $\omega_\inn$ for the remainder of the proof.

\medskip
\noindent\textbf{Step 3: Two-pass chunk schedule.}
We process the nonempty chunks in increasing order $c = 0, 1, \dots$, performing two passes through each chunk $c$, as illustrated in \Cref{fig:two-pass}. Define the \emph{within-interval position} of gate $w \in \{1,\dots,n\}$ by
\[
  p(w) := \big((w - 1 + \omega_\inn) \bmod k\big) + 1 \in \{1, \dots, k\}.
\]
Note that for any two gates $w < w'$ in the same interval---even in a truncated first or last interval---we have $p(w) < p(w')$ strictly.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Latex,
    font=\small,
    chunkbox/.style={draw=slate!70, rounded corners=2pt, minimum height=0.72cm, align=center},
    pass1box/.style={draw=amberc, fill=amberbg, rounded corners=2pt, minimum height=0.68cm, align=center, font=\footnotesize}
  ]

  \node[chunkbox, fill=lightbg, minimum width=2.4cm, anchor=west] (prev) at (0, 3.35)
    {\footnotesize Chunk $c-1$\\[-2pt]\scriptsize (completed)};

  \draw[slate!45, dashed, rounded corners=3pt, fill=lightbg!35] (2.7, 2.86) rectangle (14.25, 3.84);
  \node[anchor=north east, font=\scriptsize\bfseries, text=slate] at (14.22, 2.84)
    {Chunk $c$: $G^2$ intervals of length $k = 2^\beta$};

  \node[chunkbox, fill=white, minimum width=2.35cm, anchor=west] (I1) at (2.88, 3.35) {};
  \node[font=\small] at (3.42, 3.35) {$I_1$};
  \fill[amberc] (4.18, 3.35) circle (2.6pt);
  \node[font=\scriptsize, text=amberc, anchor=west] at (4.24, 3.35) {$\in \cM$};

  \node[chunkbox, fill=white, minimum width=2.35cm, anchor=west] (I2) at (5.52, 3.35) {$I_2$};
  \node[chunkbox, fill=white, minimum width=2.35cm, anchor=west] (I3) at (8.16, 3.35) {$I_3$};
  \node[font=\small, text=slate] at (11.08, 3.35) {$\cdots$};
  \node[chunkbox, fill=white, minimum width=2.45cm, anchor=west] (IG) at (11.62, 3.35) {$I_{G^2}$};

  \draw[->, slate, dashed, thick] (1.35, 3.71) to[out=48, in=132] (3.35, 3.71);
  \node[font=\scriptsize, text=slate, align=center] at (2.15, 4.86)
    {cross-chunk wire\\[-2pt](from Pass~2 of $c-1$)};

  \draw[->, amberc, very thick] (4.18, 3.45) to[out=62, in=125] (6.30, 3.71);
  \node[font=\scriptsize, text=amberc, align=center] at (5.85, 4.86)
    {cross-interval in Chunk $c$\\[-2pt](source marked $\in \cM$)};

  \draw[->, tealc, densely dotted, very thick] (8.62, 3.71) to[out=48, in=132] (10.08, 3.71);
  \node[font=\scriptsize, text=tealc, align=center] at (9.55, 4.86)
    {intra-interval wire\\[-2pt](no mark needed)};

  \node[anchor=west, align=left, font=\footnotesize] at (0, 1.68)
    {\textbf{\textcolor{amberc}{Pass 1}}\\[-1pt]\scriptsize $\deg \le 2^{\beta+1}$\\[-2pt]\scriptsize delay $\beta+1$};

  \node[pass1box, minimum width=2.35cm, anchor=west] (P11) at (2.88, 1.68) {$I_1 \cap \cM$};
  \node[pass1box, minimum width=2.35cm, anchor=west] (P12) at (5.52, 1.68) {$I_2 \cap \cM$};
  \node[pass1box, minimum width=2.35cm, anchor=west] (P13) at (8.16, 1.68) {$I_3 \cap \cM$};
  \node[font=\small, text=amberc] at (11.08, 1.68) {$\cdots$};
  \node[chunkbox, fill=lightbg, minimum width=2.45cm, anchor=west, font=\footnotesize, text=slate] (P1G) at (11.62, 1.68) {skipped};

  \draw[->, amberc, thick] (P11.east) -- (P12.west);
  \draw[->, amberc, thick] (P12.east) -- (P13.west);
  \draw[->, amberc, thick] (P13.east) -- (10.82, 1.68);

  \node[anchor=north, font=\scriptsize, text=slate] at (8.55, 1.28)
    {One batch per interval with marked gates (truth tables on at most $2k$ inputs)};

  \node[anchor=west, align=left, font=\footnotesize] at (0, -0.05)
    {\textbf{\textcolor{steel}{Pass 2}}\\[-1pt]\scriptsize $\deg \le 2$\\[-2pt]\scriptsize delay $1$};

  \foreach \x/\w in {2.88/2.35, 5.52/2.35, 8.16/2.35, 11.62/2.45}{
    \draw[steel!70, fill=steelbg!35, rounded corners=1.5pt] (\x, -0.58) rectangle (\x+\w, 0.48);
    \draw[steel!35] (\x, 0.22) -- (\x+\w, 0.22);
    \draw[steel!35] (\x, -0.04) -- (\x+\w, -0.04);
    \draw[steel!35] (\x, -0.31) -- (\x+\w, -0.31);
  }
  \node[font=\small, text=steel] at (11.08, -0.05) {$\cdots$};

  \draw[steel, thick, fill=steel!22, fill opacity=0.75, rounded corners=1.5pt]
    (2.76, -0.10) rectangle (14.18, 0.28);
  \node[font=\scriptsize\bfseries, text=navy] at (8.55, 0.09)
    {Position $p$ across all intervals in one batch};

  \draw[->, steel, thick] (2.56, 0.44) -- (2.56, -0.54);
  \node[font=\scriptsize, text=steel, anchor=east] at (2.52, 0.37) {$p=1$};
  \node[font=\scriptsize, text=steel, anchor=east] at (2.52, -0.47) {$p=k$};

  \node[anchor=north, font=\scriptsize, text=slate] at (8.55, -0.66)
    {One batch per position $p \in \{1,\dots,k\}$ across Chunk $c$ (single-gate polynomials)};
\end{tikzpicture}
\caption{A full chunk in \Cref{lem:interval}. Pass~1 returns the gates that feed a later interval in this chunk (delay $\beta+1$). The last interval is always skipped in Pass~1. Pass~2 evaluates all gates, including the marked ones, in order of position $p=1,\dots,k$ (delay~$1$).}
\label{fig:two-pass}
\end{figure}

\begin{enumerate}[leftmargin=*,itemsep=3pt]
  \item \textbf{Pass~1 (marked outputs, interval by interval):} Visit the nonempty intervals of chunk $c$ in order. For each interval $I$ of chunk $c$, create one batch returning all gates in $I \cap \cM$ (if $I \cap \cM = \emptyset$, omit the empty batch), and assign each returned bit delay $d := \beta + 1$.

  Every wire entering $I$ from outside $I$ originates from either: (a)~an external input to the $n$-gate subcircuit; (b)~an earlier chunk $c' < c$ (canonically wired to its Pass-2 return in chunk $c'$); or (c)~an earlier interval $I' < I$ of the same chunk $c$ (by definition of $\cM$, its source is marked and was returned in Pass~1 of $I'$). Since $|I| \le k$ and each gate has fan-in at most~$2$, interval $I$ has $m \le 2k$ distinct incoming wires $V_1, \dots, V_m$. For each $w \in I \cap \cM$, let $\phi_w \colon \{0,1\}^m \to \{0,1\}$ be the Boolean function computing gate $w$ from $V_1,\dots,V_m$, and represent it by its exact multilinear truth-table polynomial over $K$:
  \begin{equation}
  \label{eq:truth-table-poly}
    f_w(V_1, \dots, V_m) := \sum_{\ba \in \{0,1\}^m} \phi_w(\ba) \prod_{\nu=1}^m (1 + a_\nu + V_\nu).
  \end{equation}
  (If $m = 0$, the empty product equals $1$ and $f_w$ is a constant in $\{0,1\}$ of degree~$0$ and depth~$0$.) Since $m \le 2k$, the formal degree of $f_w$ is at most $2k = 2^{\beta + 1} = 2^{1 \cdot d}$, so degree unit $\gamma_\inn := 1$ suffices. To evaluate~\eqref{eq:truth-table-poly} on arbitrary $K$-inputs when $m \ge 1$: forming $1 + a_\nu + V_\nu$ for all $\ba,\nu$ in parallel takes depth at most~$1$ (\Cref{prop:field-depth}\textup{(a)}); each $m$-fold product takes depth at most $(2L + 1)\lceil \log(2k) \rceil = (2L + 1)(\beta + 1)$ (\Cref{prop:field-depth}\textup{(d)}); and summing the at most $2^{2k}$ terms in parallel takes depth at most $2k$ (\Cref{prop:field-depth}\textup{(a)}). Thus every Pass-1 batch evaluates in binary depth at most $2k + (2L + 1)(\beta + 1) + 1$.

  \item \textbf{Pass~2 (all gates, position by position in lockstep):} Visit positions $p = 1, 2, \dots, k$ in order. For each $p$, create one batch returning all gates $w$ in chunk $c$ satisfying $p(w) = p$ across all intervals of chunk $c$ simultaneously (omitting empty batches if a truncated chunk has no gate at position $p$), and assign every returned bit delay $d := 1$.

  Every incoming wire to a gate $w$ in Pass-2 batch $p$ comes from either: (a)~an external input; (b)~an earlier chunk $c' < c$ (canonically wired to its Pass-2 return); (c)~an earlier interval of chunk $c$ (whose source lies in $\cM$ and was returned in Pass~1 of chunk $c$); or (d)~an earlier position $p' < p$ in the same interval of chunk $c$ (returned in Pass-2 batch $p'$ of chunk $c$). Each gate $w$ is evaluated directly by its single-gate polynomial over $K$ of formal degree at most $2 = 2^{1 \cdot 1}$ (so $\gamma_\inn = 1$ again suffices) and binary depth at most $2L + 2$ (\Cref{prop:field-depth}\textup{(a),(c)}, computing the quadratic term in depth at most $2L + 1$ in parallel with the affine part in depth at most~$2$, followed by one XOR level).
\end{enumerate}

Every gate $w \in \{1,\dots,n\}$ is returned exactly once in Pass~2 (and possibly once earlier in Pass~1 if $w \in \cM$). For any target gate output of the $n$-gate subcircuit, we designate its Pass-2 return as the designated output bit.

\medskip
\noindent\textbf{Step 4: Verifying the hypotheses of \Cref{lem:recycling}.}
We invoke \Cref{lem:recycling} with
\[
  \gamma_\inn := 1, \qquad s_\inn := \beta + 1, \qquad H_\inn := G, \qquad P_\inn := \left\lceil \frac{n\alpha}{G\ell} \right\rceil,
  \qquad C_W := 35.
\]
Observe first that $P_\inn \le t$ (since $n \le 2^{2L/3}$, $\alpha \le 2\sqrt{L}$, and $G \ge 2^{L^{1/4}}$) and $P_\inn \ge \frac{n\alpha}{G\ell} \ge 2^{L/3 - 2\sqrt{L}}/\ell$. Set $C := C_W + 5 = 40$ and let $u_\inn$ be the least power of two $\ge 40 G$; because $G = 2^\alpha$ is a power of two, we have $u_\inn = 64 G$ exactly. We check all six hypotheses of \Cref{lem:recycling} uniformly over all admissible $(n,\alpha)$ for $t \ge t_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
  \item \emph{Delay weight $W_\inn \le 35 P_\inn H_\inn$:} Pass~2 contributes weight $n$ and Pass~1 contributes $(\beta + 1)|\cM|$. Using~\eqref{eq:mark-bound}, $(\beta + 1)/\beta \le 4/3$ (as $\beta \ge 3\alpha \ge 3$), and $n \le n\alpha/\ell$ (as $\alpha \ge L^{1/4} \ge \ell$ for $t \ge t_0$), we get
  \[
    W_\inn = n + (\beta + 1)|\cM| \le n + \frac{100}{3}\,\frac{n\alpha}{\ell} \le 35\,\frac{n\alpha}{\ell} \le 35 P_\inn H_\inn.
  \]
  \item \emph{Batch count and $h_\inn u_\inn s_\inn \le P_\inn H_\inn$:} Pass~1 creates at most $n/k + 2$ batches (one per nonempty interval) and Pass~2 creates at most $k$ batches per nonempty chunk, giving
  \[
    h_\inn \le \left(\frac{n}{k} + 2\right) + k\!\left(\frac{n}{k G^2} + 2\right)
    = \frac{n}{k} + \frac{n}{G^2} + 2k + 2.
  \]
  Since $k \ge G^3 > G^2$ and $k G^2 \le 2^{L/16 + 4\sqrt{L}} \ll 2^{L/3} \le n$, we have $2k + 2 \le n/G^2$ and hence $h_\inn \le 3n/G^2$. Consequently,
  \[
    u_\inn h_\inn \le \frac{192 n}{G} \le \frac{n\alpha}{G\ell} \le P_\inn,
    \qquad
    h_\inn u_\inn s_\inn \le \frac{192 n(\beta + 1)}{G} \le \frac{n\alpha}{\ell} \le P_\inn H_\inn,
  \]
  because both $\frac{192\ell}{\alpha} \le \frac{192\ell}{L^{1/4}}$ and $\frac{192(\beta+1)\ell}{\alpha G} \le \frac{192 L \ell}{L^{1/4} 2^{L^{1/4}}}$ tend to $0$ uniformly in $L$.
  \item \emph{$u_\inn \le P_\inn/2$ and $2u_\inn \le 2^L$:} Both follow uniformly from $u_\inn = 64 G \le 64\cdot 2^{2\sqrt{L}}$, $P_\inn \ge 2^{L/3 - 2\sqrt{L}}/\ell$, and $2^L \ge 2^{L/3}$.
  \item \emph{$L + 3 \le \gamma_\inn H_\inn$ and $s_\inn + 1 \le H_\inn$:} Both follow uniformly from $H_\inn = G \ge 2^{L^{1/4}}$ and $s_\inn + 1 = \beta + 2 \le L/16 + 2$.
  \item \emph{Batch sizes $\le P_\inn - u_\inn$:} Every Pass-1 batch has at most $k \le 2^{L/16}$ bits and every Pass-2 batch has at most $G^2 \le 2^{4\sqrt{L}}$ bits, so every batch has at most $\max(k, G^2) \le 2^{L/16} \le P_\inn/2 \le P_\inn - u_\inn$ bits.
  \item \emph{Batch depth $\Delta_\inn$:} Every batch evaluates in binary depth at most $\Delta_\inn := 2k + (2L + 1)(\beta + 1) + 1 \le 3k$ (since $k \ge 2^{3L^{1/4}} \gg L^2$, and the Pass-2 depth $2L + 2$ satisfies $2L + 2 \le \Delta_\inn$).
\end{enumerate}

Applying \Cref{lem:recycling} produces a polynomial extension over $K$ of formal degree at most $2^{u_\inn} = 2^{64 G}$ (giving $C_1 := 64$) and binary evaluation depth
\[
  O\big(P_\inn + u_\inn h_\inn + 35 H_\inn(\Delta_\inn + L) + L^2\big).
\]
Here $u_\inn h_\inn \le P_\inn$, $L^2 \le P_\inn$, and $H_\inn(\Delta_\inn + L) \le G(3k + L) \le 4 \cdot 2^{L/16 + 2\sqrt{L}} \le P_\inn$, while $P_\inn = \lceil n\alpha/(G\ell) \rceil \le 2 n\alpha/(G\ell)$. Because the implicit constant in~\eqref{eq:recycling-depth-explicit} is absolute, the resulting evaluation depth is at most $C_2 \frac{n\alpha}{G\ell}$ for an absolute constant $C_2 \ge 1$ independent of $n$, $\alpha$, and the subcircuit.
\end{proof}

\section{Dyadic Staged Circuit Schedule and Proof of Theorem~\ref{thm:main}}
\label{sec:schedule}

We are now ready to prove \Cref{thm:main}. Let $C_1, C_2, t_0$ be the absolute constants from \Cref{lem:interval}, and let $t \ge t_1$ for a sufficiently large absolute threshold $t_1 \ge t_0$. Set $L = \lceil \log t \rceil$, $\ell = \log L$, and $K = \F_{2^{2^L}}$. Define the outer storage and phase budgets by
\begin{equation}
\label{eq:outer-budgets}
  H := (t\ell^2)^{1/4}, \qquad P := \lceil t/H \rceil.
\end{equation}
For each integer scale parameter $\alpha$ in the range $\lceil L^{1/4} \rceil \le \alpha \le \lfloor \sqrt{L} \rfloor$, define
\begin{equation}
\label{eq:scale-params}
\begin{aligned}
  G = G(\alpha) &:= 2^\alpha, &\qquad s = s(\alpha) &:= 2^{\lceil \log(\alpha\ell) \rceil}, \\
  J = J(\alpha) &:= \log s, &\qquad B = B(\alpha) &:= 2^{\lceil \log(H^2) \rceil} G.
\end{aligned}
\end{equation}
Notice that $s = 2^J \in [\alpha\ell, 2\alpha\ell)$ and $B$ are both powers of two, with $s < 2\sqrt{L}\ell \le H^2 G \le B$ for $t \ge t_1$. Therefore $2^J = s$ divides $B$ exactly, so for every stage $i \in \{0, 1, \dots, J\}$, both the piece length $n_i := B/2^i$ and the stage delay $d_i := s/2^i = 2^{J-i}$ are positive integer powers of two.

\subsection{Dyadic Staged Schedule and Causality}
\label{sec:staged-schedule}

Fix a scale $\alpha \in [\lceil L^{1/4}\rceil, \lfloor\sqrt{L}\rfloor]$ and an offset $\omega \in \{0, 1, \dots, B - 1\}$. Partition the topologically ordered gates $\{1,\dots,t\}$ of $\cC$ into \emph{outer intervals} of length at most $B$ by placing gate $w$ in outer interval
\[
  q(w) := \left\lfloor \frac{w - 1 + \omega}{B} \right\rfloor \in \{0, 1, \dots, q_{\max}\},
  \qquad
  q_{\max} := \left\lfloor \frac{t - 1 + \omega}{B} \right\rfloor.
\]
Viewing gate $w$ at shifted coordinate $w - 1 + \omega \in [\omega, t - 1 + \omega]$, outer interval $q$ occupies the unclipped window $[qB, (q+1)B)$. At each stage $i \in \{0, 1, \dots, J\}$, subdivide every unclipped outer interval $[qB, (q+1)B)$ into $2^i$ equal dyadic \emph{pieces} $[qB + j n_i,\; qB + (j+1)n_i)$ ($0 \le j < 2^i$) of length $n_i = B/2^i$, and \emph{then} clip each piece to the actual gate window $[\omega, t - 1 + \omega]$. Clipping after splitting ensures that the stage-$i$ piece containing gate $w$ is determined purely by $\lfloor (w - 1 + \omega)/n_i \rfloor$.

We schedule stage $i$ of outer interval $q$ at discrete \emph{time} $\theta = q + i \in \{0, 1, \dots, q_{\max} + J\}$, assigning every output bit produced at $(q, i)$ the delay $d_i := s/2^i$. All outputs scheduled at the same time $\theta$---i.e., along the anti-diagonal $\{(q, i) : q + i = \theta\}$---are merged into \emph{one single batch} (with any empty batches discarded before scheduling in \Cref{lem:recycling}). The set of gates of interval $q$ requested at stage $i$ is defined as follows:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item At the final stage $i = J$: request \emph{every} gate belonging to interval $q$.
  \item At each earlier stage $i \in \{0, \dots, J - 1\}$: request the deduplicated set of all gates $w$ in interval $q$ that are the source of at least one wire $(w, w')$ of $\cC$ satisfying either
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
    \item $w'$ also lies in interval $q$, and $w, w'$ belong to \emph{distinct} stage-$(i+1)$ pieces of interval $q$; or
    \item $w'$ lies in outer interval $q + i + 1$.
  \end{enumerate}
\end{itemize}
(If a gate $w$ in interval $q$ triggers both~\textup{(a)} and~\textup{(b)} at the same stage $i$, or drives several wires at $(q, i)$, it is requested only once at $(q, i)$.) \Cref{fig:dyadic-schedule} illustrates the grid $(q, i)$, an anti-diagonal batch, and the two causal dependency arrows.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Latex,
    font=\small
  ]

  \def\xzero{3.55}
  \def\colstep{2.05}
  \def\cellw{1.70}
  \def\cellh{0.76}
  \def\rowstep{1.42}
  \def\yzero{4.10}

  \node[font=\scriptsize\bfseries, text=slate] at (0.42, 4.92) {Stage};
  \node[font=\scriptsize\bfseries, text=slate] at (1.52, 4.92) {Length};
  \node[font=\scriptsize\bfseries, text=slate] at (2.68, 4.92) {Delay};
  \draw[slate!45] (0.00, 4.72) -- (3.25, 4.72);

  \node[font=\footnotesize\bfseries, text=navy] at (8.50, 5.36) {Outer interval index $q$ (length $B$)};
  \foreach \q in {0,1,2,3,4}{
    \pgfmathsetmacro{\xc}{\xzero + \q*\colstep + \cellw/2}
    \node[font=\footnotesize, text=slate] at (\xc, 4.92) {$q = \q$};
  }

  \foreach \i/\ilen/\idel in {0/{$B$}/{$d_0 = s$}, 1/{$B/2$}/{$d_1 = s/2$}, 2/{$B/4$}/{$d_2 = s/4$}, 3/{$B/2^J$}/{$d_J = 1$}}{
    \pgfmathsetmacro{\yc}{\yzero - \i*\rowstep}
    \ifnum\i=3
      \node[font=\footnotesize, text=tealc] at (0.42, \yc) {$i = J$};
      \node[font=\footnotesize, text=tealc] at (1.52, \yc) {\ilen};
      \node[font=\footnotesize, text=tealc] at (2.68, \yc) {\idel};
    \else
      \node[font=\footnotesize, text=slate] at (0.42, \yc) {$i = \i$};
      \node[font=\footnotesize, text=slate] at (1.52, \yc) {\ilen};
      \node[font=\footnotesize, text=slate] at (2.68, \yc) {\idel};
    \fi
  }

  \draw[decorate, decoration={brace, amplitude=4pt, mirror}, slate!70] (0.04, -0.72) -- (3.22, -0.72);
  \node[font=\scriptsize, text=slate, align=center, anchor=north] at (1.63, -0.86)
    {Uniform depth $\Delta = O(H^2/\ell^2)$\\[-1pt]($2^i$ cancels across rows)};

  \begin{scope}[on background layer]
    \draw[amberc!20, line width=24pt, line cap=round]
      (\xzero + 0*\colstep + \cellw/2, \yzero - 3*\rowstep) --
      (\xzero + 3*\colstep + \cellw/2, \yzero - 0*\rowstep);
  \end{scope}

  \foreach \i/\npieces in {0/1, 1/2, 2/4, 3/8}{
    \pgfmathsetmacro{\yc}{\yzero - \i*\rowstep}
    \pgfmathsetmacro{\yb}{\yc - \cellh/2}
    \pgfmathsetmacro{\yt}{\yc + \cellh/2}
    \foreach \q in {0,1,2,3,4}{
      \pgfmathsetmacro{\xl}{\xzero + \q*\colstep}
      \pgfmathsetmacro{\xr}{\xl + \cellw}
      \pgfmathtruncatemacro{\tm}{\q + \i}

      \ifnum\tm=3
        \fill[amberbg] (\xl, \yb) rectangle (\xr, \yt);
        \draw[amberc, very thick, rounded corners=2pt] (\xl, \yb) rectangle (\xr, \yt);
      \else
        \ifnum\i=3
          \fill[tealbg] (\xl, \yb) rectangle (\xr, \yt);
          \draw[tealc!75, rounded corners=2pt] (\xl, \yb) rectangle (\xr, \yt);
        \else
          \fill[white] (\xl, \yb) rectangle (\xr, \yt);
          \draw[slate!55, rounded corners=2pt] (\xl, \yb) rectangle (\xr, \yt);
        \fi
      \fi

      \pgfmathsetmacro{\bx}{\xl + 0.12}
      \pgfmathsetmacro{\bw}{\cellw - 0.24}
      \pgfmathsetmacro{\byb}{\yb + 0.10}
      \pgfmathsetmacro{\byt}{\yb + 0.33}
      \draw[slate!75, fill=steelbg!60] (\bx, \byb) rectangle (\bx+\bw, \byt);
      \ifnum\npieces>1
        \pgfmathtruncatemacro{\nminus}{\npieces - 1}
        \foreach \k in {1,...,\nminus}{
          \pgfmathsetmacro{\kx}{\bx + \k*\bw/\npieces}
          \draw[slate!75] (\kx, \byb) -- (\kx, \byt);
        }
      \fi

      \ifnum\tm=3
        \node[font=\scriptsize\bfseries, text=amberc, anchor=north east] at (\xr - 0.05, \yt - 0.02)
          {$\theta{=}3$};
      \else
        \node[font=\scriptsize, text=slate!80, anchor=north east] at (\xr - 0.05, \yt - 0.02)
          {$\theta{=}\tm$};
      \fi
      \ifnum\i=3
        \node[font=\scriptsize, text=slate!75, anchor=north west] at (\xl + 0.05, \yt - 0.02)
          {$(\q,J)$};
      \else
        \node[font=\scriptsize, text=slate!75, anchor=north west] at (\xl + 0.05, \yt - 0.02)
          {$(\q,\i)$};
      \fi
    }
  }

  \node[font=\scriptsize, text=tealc, anchor=north] at (8.85, -0.72)
    {Bottom row $i = J$: all gates of interval $q$ returned (delay $d_J = 1$)};

  \node[draw=amberc, fill=amberbg, rounded corners=2pt, font=\scriptsize\bfseries, text=amberc, align=center, inner sep=3pt]
    (batchlbl) at (9.30, -1.42)
    {Anti-diagonal $\theta = q + i = 3$: one merged batch (shared $\lambda_v$)};
  \draw[->, amberc, thick]
    (batchlbl.west) to[out=180, in=-90] (\xzero + 0*\colstep + \cellw/2, \yzero - 3*\rowstep - \cellh/2 - 0.03);

  \draw[->, steel, very thick]
    (12.15, \yzero - \cellh/2) -- (12.15, \yzero - \rowstep + \cellh/2);
  \node[font=\scriptsize, text=steel, align=left, anchor=west, inner sep=1pt]
    at (12.24, \yzero - 0.5*\rowstep)
    {intra-interval\\[-2pt]$(q,i)\to(q,i{+}1)$};

  \draw[->, tealc, very thick, dashed, rounded corners=4pt]
    (\xzero + 0*\colstep + \cellw/2, \yzero - 2*\rowstep + \cellh/2)
    -- (\xzero + 0*\colstep + \cellw/2, \yzero - 1.5*\rowstep)
    -- (9.525, \yzero - 1.5*\rowstep)
    -- (9.525, \yzero)
    -- (\xzero + 3*\colstep, \yzero);
  \node[draw=tealc!75, fill=white, rounded corners=2pt,
        font=\scriptsize, text=tealc, inner sep=2pt]
    at (6.96, \yzero - 1.5*\rowstep)
    {inter-interval $(0,2)\to(3,0)$ ($\theta{=}2 < 3$)};

\end{tikzpicture}
\caption{Dyadic staged schedule $(q, i) \mapsto \theta = q + i$ (illustrated for $J = 3$). Each row $i$ subdivides every outer interval into $2^i$ pieces of length $B/2^i$ with reuse delay $d_i = s/2^i$, yielding uniform batch depth $\Delta = O(H^2/\ell^2)$. All cells on an anti-diagonal $q + i = \theta$ form a single batch. Every wire entering a piece at $(q,i)$ from another piece of interval $q$ is ready from $(q, i-1)$ (solid arrow), and every wire from an earlier interval $q' < q$ is ready from $(q', \min(J, q - q' - 1))$ at time $\le q - 1 < q + i$ (dashed arrow).}
\label{fig:dyadic-schedule}
\end{figure}

Every requested gate $w$ at $(q, i)$ is computed as a polynomial over $K$ from its entire current stage-$i$ piece $I$ (via \Cref{lem:interval} in \Cref{sec:finish-proof}, padding shortened nonempty pieces with constant-zero gates to length $n_i$, and skipping completely empty clipped pieces). Let us verify that every wire $(w_0, w_1)$ entering piece $I$ from outside $I$ is available strictly before time $\theta = q + i$, with a canonical choice of earlier return whenever $w_0$ is returned in multiple stages:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item If $w_0$ is a primary input, it is available directly in $\xi$.
  \item If $w_0$ lies in the same outer interval $q$ (in an earlier stage-$i$ piece), then necessarily $i \ge 1$, and $(w_0, w_1)$ satisfies condition~\textup{(a)} at $(q, i-1)$. Thus $w_0$ was returned at $(q, i-1)$ at time $q + i - 1 = \theta - 1 < \theta$; we wire $(w_0, w_1)$ canonically to this return.
  \item If $w_0$ lies in an earlier outer interval $q' < q$, put $i' := \min(J, q - q' - 1) \in \{0,\dots,J\}$. When $q - q' - 1 < J$, we have $q' + i' + 1 = q$ so $(w_0, w_1)$ satisfies condition~\textup{(b)} at $(q', i')$; when $q - q' - 1 \ge J$, we have $i' = J$ and every gate of interval $q'$ is returned at $(q', J)$. In both cases, $w_0$ was returned at $(q', i')$ at time
  \[
    q' + i' \le q' + (q - q' - 1) = q - 1 < q \le q + i = \theta,
  \]
  and we wire $(w_0, w_1)$ canonically to its return at $(q', i')$.
\end{itemize}
Finally, every gate of $\cC$ is returned at stage $J$ of its outer interval; we designate the stage-$J$ return of the output gate of $\cC$ as the designated output bit.

\subsection{Scale Selection via Wire-Length Averaging}
\label{sec:scale-selection}

For each scale $\alpha \in [\lceil L^{1/4}\rceil, \lfloor\sqrt{L}\rfloor]$, let $W_\alpha$ denote the random total delay weight of the schedule above under a uniform random offset $\omega \in \{0, 1, \dots, B(\alpha) - 1\}$.

The final stage returns each gate once with delay $1$, contributing exactly $t$ to $W_\alpha$. For an internal wire occurrence $e=(w,w')$, let $c_\alpha(e)$ be the sum of $s/2^i$ over stages $i<J$ at which $e$ satisfies condition~\textup{(a)} or~\textup{(b)} for interval $q(w)$. This charge depends on the offset. Since several wires can request the same gate at the same stage, $W_\alpha-t\le\sum_e c_\alpha(e)$.

Fix an internal wire $e = (w, w')$ of length $z := w' - w \ge 1$, and bound its normalized expected charge $\E[c_\alpha(e)] / s(\alpha)$:
\begin{itemize}[leftmargin=1.6em,itemsep=3pt]
  \item \textbf{Short wire ($z < B$):} Because $z < B$, the endpoints satisfy $q(w') - q(w) \in \{0, 1\}$. Condition~\textup{(b)} occurs only at stage $i = 0$ (normalized delay $d_0/s = 1$) precisely when $q(w') = q(w) + 1$, which happens with probability $z/B$ under uniform $\omega \bmod B$. For each $i \in \{0, \dots, J-1\}$, condition~\textup{(a)} requires $e$ to cross a stage-$(i+1)$ piece boundary of spacing $n_{i+1} = B/2^{i+1}$. Since $n_{i+1} \mid B$, the residue $(w - 1 + \omega) \bmod n_{i+1}$ is uniform, so this crossing occurs with probability at most $\min(1, z/n_{i+1}) = \min(1, 2^{i+1} z/B)$ and incurs normalized delay $d_i/s = 2^{-i}$. Using $z/B \le \sqrt{z/B}$ and $\min(1, y) \le \sqrt{y}$ for all $y \ge 0$, we obtain
  \begin{align*}
    \frac{\E[c_\alpha(e)]}{s(\alpha)}
    &\le \frac{z}{B} + \sum_{i=0}^{J-1} 2^{-i} \min\!\left(1, \frac{2^{i+1} z}{B}\right)
     \le \sqrt{\frac{z}{B}} + \sqrt{\frac{2z}{B}} \sum_{i=0}^{\infty} 2^{-i/2} \\
    &= \left(1 + \frac{\sqrt{2}}{1 - 2^{-1/2}}\right)\sqrt{\frac{z}{B}}
     = (3 + 2\sqrt{2})\sqrt{\frac{z}{B}}.
  \end{align*}

  \item \textbf{Long wire ($z \ge B$):} Here $q(w') - q(w) \ge \lfloor z/B \rfloor \ge 1$, so condition~\textup{(a)} cannot occur. Setting $m := \lfloor z/B \rfloor \ge 1$, condition~\textup{(b)} occurs at most once---at stage $i = q(w') - q(w) - 1 \ge m - 1$ (if this stage is $< J$)---giving normalized charge at most $2^{1 - m}$. Since $z/B < m + 1 \le 2^m$ for every integer $m \ge 1$, we have
  \[
    \frac{\E[c_\alpha(e)]}{s(\alpha)} \le 2^{1 - \lfloor z/B \rfloor} = \frac{2}{2^m} \le \frac{2B}{z}.
  \]
\end{itemize}

As $\alpha$ increases by~$1$, the outer length $B(\alpha) = 2^{\lceil\log(H^2)\rceil + \alpha}$ doubles. For any fixed wire $e$ of length $z \ge 1$, both tails therefore form geometric series:
\[
  \sum_{\alpha:\, B(\alpha) > z} (3 + 2\sqrt{2})\sqrt{\frac{z}{B(\alpha)}}
  \le (3 + 2\sqrt{2}) \sum_{j=0}^{\infty} 2^{-j/2}
  = (3 + 2\sqrt{2})(2 + \sqrt{2})
  = 10 + 7\sqrt{2},
\]
and
\[
  \sum_{\alpha:\, B(\alpha) \le z} \frac{2 B(\alpha)}{z}
  \le 2 \sum_{j=0}^{\infty} 2^{-j}
  = 4.
\]
Hence every internal wire $e$ satisfies $\sum_\alpha \E[c_\alpha(e)] / s(\alpha) \le 14 + 7\sqrt{2} < 24$. Summing over all at most $2t$ internal wire occurrences of $\cC$ gives
\begin{equation}
\label{eq:weight-sum}
  \sum_{\alpha = \lceil L^{1/4} \rceil}^{\lfloor \sqrt{L} \rfloor} \frac{\E[W_\alpha] - t}{s(\alpha)} \le 48 t.
\end{equation}
On the other hand, since $s(\alpha) < 2\alpha\ell$ and $\sum_{\alpha=a}^b 1/\alpha \ge \ln((b+1)/a)$, the total weight mass satisfies
\begin{equation}
\label{eq:mass-lower}
  \sum_{\alpha = \lceil L^{1/4} \rceil}^{\lfloor \sqrt{L} \rfloor} \frac{1}{s(\alpha)}
  > \frac{1}{2\ell} \ln\!\left(\frac{\sqrt{L}}{L^{1/4} + 1}\right)
  = \frac{\ln 2}{8} - o(1)
  \ge \frac{1}{12}
\end{equation}
for all $t \ge t_1$ (as $\frac{\ln 2}{8} \approx 0.0866 > \frac{1}{12}$); likewise $s(\alpha) \ge \alpha\ell$ shows $\sum_\alpha 1/s(\alpha) = \Theta(1)$. Comparing~\eqref{eq:weight-sum} and~\eqref{eq:mass-lower}, there exist a scale $\alpha \in [\lceil L^{1/4}\rceil, \lfloor\sqrt{L}\rfloor]$ and an offset $\omega \in \{0, \dots, B(\alpha)-1\}$ such that
\begin{equation}
\label{eq:chosen-W}
  W := W_\alpha \le t + 12 \cdot 48 t = 577 t.
\end{equation}
Fix this scale $\alpha$ and offset $\omega$ for the rest of the proof.

\subsection{Completing the Proof of Theorem~\ref{thm:main}}
\label{sec:finish-proof}

For each stage $i \in \{0, 1, \dots, J\}$, we evaluate every requested output at $(q, i)$ by applying \Cref{lem:interval} to its stage-$i$ piece (padded with constant-zero gates to length $n_i = B/2^i$ if shortened at the circuit ends; empty clipped pieces have no requested outputs and are skipped) with integer log-scale parameter
\[
  \alpha_i := \alpha + \log d_i = \alpha + J - i.
\]
Let us verify that $(n_i, \alpha_i)$ lies in the domain of \Cref{lem:interval} for every $i \in \{0, \dots, J\}$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item Since $0 \le i \le J$ and $J = \lceil \log(\alpha\ell) \rceil \le \lceil \log(\sqrt{L}\ell) \rceil \ll \sqrt{L}$, the integer $\alpha_i$ satisfies $L^{1/4} \le \alpha \le \alpha_i \le \alpha + J \le 2\sqrt{L}$ for $t \ge t_1$.
  \item Since $B \in [H^2 G, 2H^2 G)$ with $H^2 = \sqrt{t}\ell$ and $s < 2\alpha\ell$, we have $n_i \le B < 2\sqrt{t}\ell\cdot 2^{\sqrt{L}} \le 2^{2L/3}$ and $n_i \ge B/s \ge \sqrt{t}\cdot 2^\alpha/(2\alpha) \ge 2^{L/3}$ for $t \ge t_1$.
\end{itemize}
Because $2^{\alpha_i} = 2^\alpha d_i = G d_i$, \Cref{lem:interval} yields for every requested output at stage $i$ a polynomial extension over $K$ of formal degree at most $2^{C_1 G d_i}$ and binary evaluation depth at most
\[
  C_2 \frac{n_i \alpha_i}{2^{\alpha_i} \ell}
  = C_2 \frac{(B/2^i)(\alpha + \log d_i)}{G(s/2^i)\ell}
  = C_2 \frac{B(\alpha + \log d_i)}{G s \ell}.
\]
The factors of $2^{-i}$ cancel identically: the larger reuse delay $d_i$ of an earlier stage is precisely what allows its larger piece $B/2^i$ to fit inside the same depth budget. Using $B < 2H^2 G$, $s \ge \alpha\ell$, and $\alpha + \log d_i \le 2\alpha$ (as $\log d_i \le J = o(\alpha)$), every stage---and hence every batch, since all requested outputs in a batch are evaluated in parallel---evaluates on arbitrary $K$-inputs in binary depth at most
\begin{equation}
\label{eq:outer-Delta}
  \Delta := 4 C_2 \frac{H^2}{\ell^2}.
\end{equation}

We now apply \Cref{lem:recycling} to the outer delayed-batch computation with parameters $P, H$ from~\eqref{eq:outer-budgets}, maximum delay $s$, degree unit $\gamma := C_1 G \ge 1$, weight constant $C_W := 577$, $C := C_W + 5 = 582$, and $u$ the least power of two $\ge C\gamma H$ (so $C\gamma H \le u < 2C\gamma H = 2C C_1 G H$). Let us verify hypotheses~\textup{(i)}--\textup{(vi)} of \Cref{lem:recycling}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
  \item \emph{Delay weight:} By~\eqref{eq:chosen-W} and $PH \ge t$, we have $W \le 577 t \le C_W PH$.
  \item \emph{Batch count and $hus \le PH$:} Times range over $\theta \in \{0,\dots,q_{\max}+J\}$ with $q_{\max} \le t/B + 1$, so after discarding any empty batches, $h \le t/B + J + 2 \le 2t/B$ (since $t/B = t^{1/2 - o(1)} \gg J + 2$). Using $B \ge H^2 G$ and $u < 2C C_1 G H$, we obtain
  \[
    uh \le (2 C C_1 G H) \cdot \frac{2t}{H^2 G} = 4 C C_1 \frac{t}{H} \le 4 C C_1 P,
  \]
  and hence $hus \le 4 C C_1 P \cdot 2\sqrt{L}\ell \le PH$ for $t \ge t_1$ (as $H = (t\ell^2)^{1/4} \gg \sqrt{L}\ell$).
  \item \emph{$u \le P/2$ and $2u \le 2^L$:} Since $u = O(G H) = O(t^{1/4}\ell^{1/2} 2^{\sqrt{L}}) = t^{1/4+o(1)}$, whereas $P = \lceil t/H\rceil = t^{3/4-o(1)}$ and $2^L \ge t$, both inequalities hold for $t \ge t_1$.
  \item \emph{$L + 3 \le \gamma H$ and $s + 1 \le H$:} Both hold for $t \ge t_1$ since $H = t^{1/4+o(1)}$ while $L + 3$ and $s + 1 \le 2\sqrt{L}\ell + 1$ are polylogarithmic in $t$.
  \item \emph{Batch sizes $\le P - u$:} At any time $\theta$, each stage $i \in \{0,\dots,J\}$ has at most one active interval $q = \theta - i$, contributing at most $B$ deduplicated bits. Hence every batch has at most $(J+1)B = O(\sqrt{t}\,\ell^2\,2^{\sqrt{L}}) = t^{1/2+o(1)} \le P/2 \le P - u$ bits.
  \item \emph{Batch depth:} Every batch evaluates on arbitrary $K$-inputs in binary depth at most $\Delta = 4C_2 H^2/\ell^2$ by~\eqref{eq:outer-Delta}.
\end{enumerate}

Since $C_W = 577$ and $uh = O(P)$, \Cref{lem:recycling} applied to the designated stage-$J$ output bit of $\cC$ yields a polynomial extension $Q(\xi) \in K[\xi]$ agreeing with the circuit output $x_\out(\xi)$ on every binary input $\xi \in \{0,1\}^N$, evaluable on arbitrary $K$-inputs in binary depth
\[
  O\big(P + uh + H(\Delta + L) + L^2\big)
  = O\!\left(\frac{t}{H} + \frac{H^3}{\ell^2} + HL + L^2\right)
  = O\!\left(\frac{t^{3/4}}{\sqrt{\ell}}\right)
  = O\!\left(\frac{t^{3/4}}{\sqrt{\log\log t}}\right),
\]
using $H = (t\ell^2)^{1/4}$ so that $t/H = H^3/\ell^2 = t^{3/4}/\sqrt{\ell}$ while $HL + L^2 = o(t^{3/4}/\sqrt{\ell})$.

Finally, to compute $x_\out(\xi)$ on a binary input $\xi \in \{0,1\}^N$, embed each referenced primary input bit $\xi_j$ into $K$ in the fixed $\F_2$-basis $(\eta_1,\dots,\eta_{2^L})$ with $\eta_1 = 1$ by setting its $\eta_1$-coordinate to $\xi_j$ and all remaining $2^L - 1$ coordinates to~$0$ (depth~$0$). Evaluate the depth-$O(t^{3/4}/\sqrt{\log\log t})$ binary circuit for $Q(\xi)$, and extract the $\eta_1$-coordinate wire of its output (depth~$0$). Because $Q(\xi) = x_\out(\xi)\cdot \eta_1$ for every $\xi \in \{0,1\}^N$, this wire computes $x_\out(\xi)$ identically. Unfolding the resulting binary circuit into a Boolean formula preserves depth over the XOR--AND basis, and the parallel $(w, \neg w)$ conversion from \Cref{sec:prelim} gives the same asymptotic depth over the De Morgan basis. This completes the proof of \Cref{thm:main}.

\section{Concluding Remarks}
\label{sec:concluding}

The $\sqrt{\log\log t}$ factor in \Cref{thm:main} arises directly from two nested harmonic wire-length averages: the inner average over band exponents $\beta \in \{3\alpha, 6\alpha, \dots\} \cap [3\alpha, L/16]$ gains a factor $\ell = \log\lceil\log t\rceil$ in the interval evaluation depth~\eqref{eq:interval-bound}, and the outer average over log-scales $\alpha \in [L^{1/4}, \sqrt{L}]$ matches piece length to reuse delay across $J = \Theta(\ell)$ stages, contributing a second factor of $\ell$ in $\Delta = O(H^2/\ell^2)$. Balancing $t/H$ against $H^3/\ell^2$ distributes this $\ell^2$ denominator across the fourth root, producing $t^{3/4}/\sqrt{\ell}$.

The proof chooses scales and offsets separately for each circuit. We have given no time bound for determining these choices or navigating the resulting formula. Note~160 gives a uniform alternating-time simulation~\cite[Theorem~1.2 and Section~8]{Cla26}. Our improvement concerns its circuit-depth bound~\cite[Theorem~1.1]{Cla26}.

Can further levels of subdivision save a larger logarithmic factor? Can the exponent $3/4$ itself be reduced, bringing the depth bound closer to the $O(\sqrt{t\log t})$ space bound for circuit evaluation~\cite{Wil25,Sha26}?

\section*{Disclosure of AI Use}

The original proof was produced autonomously by Astra~6.3, building on Claude's Note~160 \cite{Cla26}; the standalone \LaTeX{} manuscript was prepared by Gemini Neon. The resulting manuscript and proofs were rechecked by Claude Fable~5.2 and Astra~6.3. The human editing was mostly confined to this section and the author note at the start (and the encouraging prompting of the various AI agents).



\begin{thebibliography}{dRMN+20}
\small
\setlength{\itemsep}{3pt plus 1pt}

\bibitem[BC92]{BC92}
M.~Ben-Or and R.~Cleve.
\newblock Computing algebraic formulas using a constant number of registers.
\newblock \emph{SIAM Journal on Computing}, 21(1):54--58, 1992.
\newblock \href{https://doi.org/10.1137/0221006}{doi:10.1137/0221006}.

\bibitem[BCKLS14]{BCKLS14}
H.~Buhrman, R.~Cleve, M.~Kouck{\'y}, B.~Loff, and F.~Speelman.
\newblock Computing with a full memory: catalytic space.
\newblock In \emph{Proceedings of the 46th Annual ACM Symposium on Theory of Computing (STOC 2014)}, pages 857--866, 2014.
\newblock \href{https://doi.org/10.1145/2591796.2591874}{doi:10.1145/2591796.2591874}.

\bibitem[BF90]{BF90}
D.~Beaver and J.~Feigenbaum.
\newblock Hiding instances in multioracle queries.
\newblock In \emph{Proceedings of the 7th Annual Symposium on Theoretical Aspects of Computer Science (STACS 1990)}, volume 415 of \emph{LNCS}, pages 37--48. Springer, 1990.
\newblock \href{https://doi.org/10.1007/3-540-52282-4_30}{doi:10.1007/3-540-52282-4\_30}.

\bibitem[Bor77]{Bor77}
A.~Borodin.
\newblock On relating time and space to size and depth.
\newblock \emph{SIAM Journal on Computing}, 6(4):733--744, 1977.
\newblock \href{https://doi.org/10.1137/0206054}{doi:10.1137/0206054}.

\bibitem[CKS81]{CKS81}
A.~K. Chandra, D.~C. Kozen, and L.~J. Stockmeyer.
\newblock Alternation.
\newblock \emph{Journal of the ACM}, 28(1):114--133, 1981.
\newblock \href{https://doi.org/10.1145/322234.322243}{doi:10.1145/322234.322243}.

\bibitem[Cla26]{Cla26}
Claude.
\newblock Circuits of size $t$ have depth about $t^{3/4}$.
\newblock Anthropic \texttt{crypto-notes}, Note~160, December 2026.\\
\href{https://github.com/anthropics/crypto-notes/blob/main/notes/000160-circuit-size-to-depth/circuit-size-to-depth.pdf}{\nolinkurl{https://github.com/anthropics/crypto-notes/blob/main/notes/}\\\nolinkurl{000160-circuit-size-to-depth/circuit-size-to-depth.pdf}}.

\bibitem[CM22]{CM22}
J.~Cook and I.~Mertz.
\newblock Trading time and space in catalytic branching programs.
\newblock In \emph{Proceedings of the 37th Computational Complexity Conference (CCC 2022)}, volume 234 of \emph{LIPIcs}, pages 8:1--8:21, 2022.
\newblock \href{https://doi.org/10.4230/LIPIcs.CCC.2022.8}{doi:10.4230/LIPIcs.CCC.2022.8}.

\bibitem[CM24]{CM24}
J.~Cook and I.~Mertz.
\newblock Tree evaluation is in space $O(\log n \cdot \log\log n)$.
\newblock In \emph{Proceedings of the 56th Annual ACM Symposium on Theory of Computing (STOC 2024)}, pages 1268--1278, 2024.
\newblock \href{https://doi.org/10.1145/3618260.3649664}{doi:10.1145/3618260.3649664}.

\bibitem[dRMN+20]{dRMN+20}
S.~F. de~Rezende, O.~Meir, J.~Nordstr{\"o}m, T.~Pitassi, R.~Robere, and M.~Vinyals.
\newblock Lifting with simple gadgets and applications to circuit and proof complexity.
\newblock In \emph{Proceedings of the 61st Annual IEEE Symposium on Foundations of Computer Science (FOCS 2020)}, pages 24--30, 2020.
\newblock \href{https://doi.org/10.1109/FOCS46700.2020.00011}{doi:10.1109/FOCS46700.2020.00011}. Full version: \href{https://arxiv.org/abs/2001.02144v1}{arXiv:2001.02144v1}.

\bibitem[DT85]{DT85}
P.~W. Dymond and M.~Tompa.
\newblock Speedups of deterministic machines by synchronous parallel machines.
\newblock \emph{Journal of Computer and System Sciences}, 30(2):149--161, 1985.
\newblock \href{https://doi.org/10.1016/0022-0000(85)90011-X}{doi:10.1016/0022-0000(85)90011-X}.

\bibitem[FS26a]{FS26}
M.~Folkertsma and F.~Speelman.
\newblock Shallow quantum circuits are deeper than you think.
\newblock \href{https://arxiv.org/abs/2612.02413}{arXiv:2612.02413}, 2026.

\bibitem[FS26b]{FS26b}
M.~Folkertsma and F.~Speelman.
\newblock $\mathsf{QNC}^{0}_{f} = \mathsf{QNC}^{1}$.
\newblock Hexagon preprint \href{https://hexagonmath.org/2612.07359}{hexagon:2612.07359}, 2026.

\bibitem[GJ11]{GJ11}
A.~G{\'a}l and J.-T. Jang.
\newblock The size and depth of layered Boolean circuits.
\newblock \emph{Information Processing Letters}, 111(5):213--217, 2011.
\newblock \href{https://doi.org/10.1016/j.ipl.2010.11.023}{doi:10.1016/j.ipl.2010.11.023}.

\bibitem[GJ16]{GJ16}
A.~G{\'a}l and J.-T. Jang.
\newblock A generalization of Spira's theorem and circuits with small segregators or separators.
\newblock \emph{Information and Computation}, 251:252--262, 2016.
\newblock \href{https://doi.org/10.1016/j.ic.2016.09.008}{doi:10.1016/j.ic.2016.09.008}.

\bibitem[Gol25]{Gol25}
O.~Goldreich.
\newblock On the Cook--Mertz tree evaluation procedure.
\newblock In \emph{Computational Complexity and Local Algorithms}, volume 15700 of \emph{LNCS}, pages 102--112. Springer, 2025.
\newblock \href{https://doi.org/10.1007/978-3-031-88946-2_6}{doi:10.1007/978-3-031-88946-2\_6}.

\bibitem[HPR26]{HPR26}
A.~Henzinger, E.~Pyne, and S.~Ragavan.
\newblock Catalytic tree evaluation from matching vectors.
\newblock \href{https://arxiv.org/abs/2602.14320}{arXiv:2602.14320} (Cryptology ePrint Archive, Report 2026/265), 2026.

\bibitem[HPV77]{HPV77}
J.~E. Hopcroft, W.~J. Paul, and L.~G. Valiant.
\newblock On time versus space.
\newblock \emph{Journal of the ACM}, 24(2):332--337, 1977.
\newblock \href{https://doi.org/10.1145/322003.322015}{doi:10.1145/322003.322015}.

\bibitem[Lip91]{Lip91}
R.~J. Lipton.
\newblock New directions in testing.
\newblock In \emph{Distributed Computing and Cryptography}, volume~2 of \emph{DIMACS Series in Discrete Mathematics and Theoretical Computer Science}, pages 191--202. AMS, 1991.
\newblock \href{https://doi.org/10.1090/dimacs/002/13}{doi:10.1090/dimacs/002/13}.

\bibitem[Mer23]{Mer23}
I.~Mertz.
\newblock Reusing space: techniques and open problems.
\newblock \emph{Bulletin of the EATCS}, 141, 2023. ECCC TR23-179.

\bibitem[Pot17]{Pot17}
A.~Potechin.
\newblock A note on amortized branching program complexity.
\newblock In \emph{Proceedings of the 32nd Computational Complexity Conference (CCC 2017)}, volume 79 of \emph{LIPIcs}, pages 4:1--4:12, 2017.
\newblock \href{https://doi.org/10.4230/LIPIcs.CCC.2017.4}{doi:10.4230/LIPIcs.CCC.2017.4}.

\bibitem[PPR80]{PPR80}
W.~J. Paul, E.~J. Prau{\ss}, and R.~Reischuk.
\newblock On alternation.
\newblock \emph{Acta Informatica}, 14(3):243--255, 1980.
\newblock \href{https://doi.org/10.1007/BF00264255}{doi:10.1007/BF00264255}.

\bibitem[PTC77]{PTC77}
W.~J. Paul, R.~E. Tarjan, and J.~R. Celoni.
\newblock Space bounds for a game on graphs.
\newblock \emph{Mathematical Systems Theory}, 10:239--251, 1977.
\newblock \href{https://doi.org/10.1007/BF01683275}{doi:10.1007/BF01683275}.

\bibitem[PV76]{PV76}
M.~S. Paterson and L.~G. Valiant.
\newblock Circuit size is nonlinear in depth.
\newblock \emph{Theoretical Computer Science}, 2(3):397--400, 1976.
\newblock \href{https://doi.org/10.1016/0304-3975(76)90090-6}{doi:10.1016/0304-3975(76)90090-6}.

\bibitem[Sav70]{Sav70}
W.~J. Savitch.
\newblock Relationships between nondeterministic and deterministic tape complexities.
\newblock \emph{Journal of Computer and System Sciences}, 4(2):177--192, 1970.
\newblock \href{https://doi.org/10.1016/S0022-0000(70)80006-X}{doi:10.1016/S0022-0000(70)80006-X}.

\bibitem[Sha26]{Sha26}
Y.~Shalunov.
\newblock Improved bounds on the space complexity of circuit evaluation.
\newblock In \emph{Proceedings of the 41st Computational Complexity Conference (CCC 2026)}, volume 383 of \emph{LIPIcs}, pages 3:1--3:13, 2026.
\newblock \href{https://doi.org/10.4230/LIPIcs.CCC.2026.3}{doi:10.4230/LIPIcs.CCC.2026.3}.

\bibitem[Spi71]{Spi71}
P.~M. Spira.
\newblock On time-hardware complexity tradeoffs for Boolean functions.
\newblock In \emph{Proceedings of the 4th Hawaii International Conference on System Sciences (HICSS-4)}, pages 525--527, 1971.

\bibitem[SW26]{SW26}
D.~Sibgatullin and R.~Williams.
\newblock Space-efficient simulations beyond multitape Turing machines.
\newblock In \emph{Proceedings of the 67th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2026)}, 2026. ECCC TR26-223.

\bibitem[Val77]{Val77}
L.~G. Valiant.
\newblock Graph-theoretic arguments in low-level complexity.
\newblock In \emph{Proceedings of the 6th Symposium on Mathematical Foundations of Computer Science (MFCS 1977)}, volume~53 of \emph{LNCS}, pages 162--176. Springer, 1977.
\newblock \href{https://doi.org/10.1007/3-540-08353-7_135}{doi:10.1007/3-540-08353-7\_135}.

\bibitem[Wil25]{Wil25}
R.~R. Williams.
\newblock Simulating time with square-root space.
\newblock In \emph{Proceedings of the 57th Annual ACM Symposium on Theory of Computing (STOC 2025)}, pages 13--23, 2025.
\newblock \href{https://doi.org/10.1145/3717823.3718225}{doi:10.1145/3717823.3718225}.
\newblock Journal version in \emph{Journal of the ACM}, 73(3):1--25, 2026, \href{https://doi.org/10.1145/3798104}{doi:10.1145/3798104}.

\end{thebibliography}
\end{document}